\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Dimension and order of Sobolev spaces with integrable derivatives},pdfsubject={Isomorphic classification of Sobolev spaces}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\M}{\mathcal M}
\DeclareMathOperator{\Sym}{Sym}
\title[Isomorphism invariants of Sobolev spaces]
{Isomorphisms determine the differentiability order
and Euclidean dimension of Sobolev spaces}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{9 December 2026}

\begin{document}
\begin{abstract}
Let $n\ge2$ and let $m,k,u$ be positive integers. If
$W^{k,1}(\R^n)$ is isomorphic to a complemented subspace of
$W^{u,1}(\R^m)$, then $n\le m$ and $u$ divides $k$; if $n=m$,
then $k=u$. Consequently, the Banach space isomorphism class determines
both the dimension and the derivative order in dimensions at least two.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

All Sobolev spaces in this paper consist of real-valued functions,
and all linear operators are real linear. For integers $d\ge1$
and $s\ge0$, let $X_{d,s}=W^{s,1}(\R^d;\R)$, with norm
\[
 N_{d,s}(f)=\sum_{\substack{\alpha\in\mathbb N_0^d\\|\alpha|\le s}}
                  \|D^\alpha f\|_{L^1(\R^d)}.
\]
Here $\alpha=(\alpha_1,\ldots,\alpha_d)$,
$|\alpha|=\alpha_1+\cdots+\alpha_d$, $D^0f=f$, and all derivatives
are distributional. Indices attached to derivatives on $\R^d$ belong
to $\mathbb N_0^d$; thus sums such as $\sum_{|\alpha|=s}$ run over
that set. We use $\beta\le\alpha$ for coordinatewise comparison and
$\binom\alpha\beta=\prod_{j=1}^d\binom{\alpha_j}{\beta_j}$.
We also write $\alpha!=\prod_{j=1}^d\alpha_j!$ and
$\binom{s}{\alpha}=s!/\alpha!$ when $|\alpha|=s$.
The notation $X\simeq Y$ means that there is a bounded linear
isomorphism from $X$ onto $Y$ with bounded inverse.

Pe\l czy\'nski and Wojciechowski asked whether the dimension and the
derivative order determine the isomorphism classes of these spaces on
the cube \cite[\S4]{pw-survey}. With $I=(0,1)$,
their question is whether
\[
 W^{k,1}(I^n)\simeq W^{u,1}(I^m)
 \quad\Longrightarrow\quad (n,k)=(m,u)
 \qquad(n,m\ge2,\ k,u\ge1).
\]
The cube admits a bounded Sobolev extension operator of every integer
order. Their isomorphism theorem for extension domains therefore gives
$W^{s,1}(I^d)\simeq X_{d,s}$ \cite[Theorem~10]{pw-survey}, so the
cube and whole-space questions are equivalent. For $d\ge2$ and $s\ge1$,
they proved that $X_{d,s}$ is uncomplemented in its bidual and is not
isomorphic to a complemented subspace of a Banach lattice
\cite[Theorem~1.1 and Corollary~1.2]{pw}, extending Kislyakov's
nonisomorphism result for $L^1$ spaces \cite{kis}. In dimension one,
$X_{1,s}\simeq L^1(\R)$ for every $s\ge1$
\cite[Proposition~6.4]{ps}.

For positive dimensions and derivative orders, a
surjective linear isometry $T:X_{n,k}\to X_{m,u}$ requires
$(n,k)=(m,u)$ and has the form
$(Tf)(y)=cf(Sy+b)$, where $S$ is a signed permutation matrix,
$b\in\R^n$, and $c\in\{-1,1\}$, when the spaces
carry the norms $N_{d,s}$ \cite[Theorem~1.1]{hamad}.
We prove the following restriction on complemented embeddings.

\begin{theorem}\label{thm:main}
Let $n\ge2$ and $m,k,u\ge1$. Suppose that there are bounded linear
operators
\[
 J:X_{n,k}\longrightarrow X_{m,u},\qquad
 P:X_{m,u}\longrightarrow X_{n,k},\qquad PJ=I_{X_{n,k}}.
\]
Then $n\le m$ and $u\mid k$. If $n=m$, then $u=k$.
\end{theorem}

The hypothesis is equivalent to the existence of a complemented copy of
$X_{n,k}$ in $X_{m,u}$. Indeed,
$\|f\|_{X_{n,k}}\le\|P\|\|Jf\|_{X_{m,u}}$ makes $J$ an isomorphism
onto its closed range, and $(JP)^2=JP$ with range $J(X_{n,k})$.
Conversely, an isomorphism $J$ onto a complemented subspace with
projection $\Pi$ gives $P=J^{-1}\Pi$. The divisibility condition is
stronger than the inequality $u\le k$: for example, it excludes a
complemented copy of $W^{3,1}(\R^2)$ in $W^{2,1}(\R^3)$.

For a fixed order $s\ge1$, complemented embeddings exist whenever
$n<m$. Choose $\eta\in C_c^\infty(\R^{m-n})$ with $\int\eta=1$ and
define
\[
 \begin{split}
 J:X_{n,s}\longrightarrow X_{m,s},&\qquad
       (Jf)(x,z)=f(x)\eta(z),\\
 P:X_{m,s}\longrightarrow X_{n,s},&\qquad
       (PG)(x)=\int_{\R^{m-n}}G(x,z)\,dz.
 \end{split}
\]
For $|\alpha|+|\beta|\le s$, the mixed derivative of $Jf$ is
$(D^\alpha f)(x)(D^\beta\eta)(z)$, and Fubini's theorem gives
\[
 N_{m,s}(Jf)
 =\sum_{|\alpha|+|\beta|\le s}
        \|D^\alpha f\|_1\|D^\beta\eta\|_1
 \le N_{n,s}(f)N_{m-n,s}(\eta).
\]
Here $\alpha\in\mathbb N_0^n$ and $\beta\in\mathbb N_0^{m-n}$.
For $G\in C_c^\infty(\R^m)$, differentiation under the integral gives
$D^\alpha PG=P(D_x^\alpha G)$ and
$\|P(D_x^\alpha G)\|_1\le\|D_x^\alpha G\|_1$. Summation and density
extend $P$ to a bounded operator with $N_{n,s}(PG)\le N_{m,s}(G)$;
its extension agrees with the displayed integral by the $L^1$ estimate.
Finally, $PJ=I$.

\begin{corollary}\label{cor:classification}
Let $n,m,k,u$ be positive integers. Then
$X_{n,k}\simeq X_{m,u}$ if and only if either $n=m=1$, or
$n=m\ge2$ and $k=u$.
\end{corollary}

\begin{proof}
Let $T:X_{n,k}\to X_{m,u}$ be an isomorphism. If exactly one of $n,m$
is at least two, Theorem~\ref{thm:main}, applied to $T$ or $T^{-1}$
with that dimension as the source, gives a contradiction. If both are
at least two, application to $(J,P)=(T,T^{-1})$ and
$(J,P)=(T^{-1},T)$ gives $n\le m$, $m\le n$, $u\mid k$, and
$k\mid u$. Hence $n=m$ and $k=u$.

For $n=m=1$, Proposition~6.4 of \cite{ps}, with $p=1$ and
$S=\R$, gives $X_{1,s}\simeq L^1(\R)$ for every $s\ge1$. Hence $X_{1,k}\simeq X_{1,u}$ for all positive
$k,u$. For equal dimensions and orders the identity gives the
remaining converse.
\end{proof}

In the proofs write $Y=\R^m$, equipped with Lebesgue measure $dy$;
thus $W^{u,1}(Y)=X_{m,u}$.
We use $e_\xi(x)=e^{i\xi\cdot x}$ to combine two real trigonometric
calculations. If $T$ is real linear and $f,g$ are real functions in
its domain, the notation $T(f+ig)$ denotes the pair $Tf+iTg$.
In particular, for real $h$ for which both inputs belong to the domain,
\[
 T(he_\xi)=T(h\cos(\xi\cdot x))+iT(h\sin(\xi\cdot x)).
\]
The absolute value of a scalar pair is
$|a+ib|=(a^2+b^2)^{1/2}$. The usual derivative-sum formulas define
the corresponding norms of pairs of real Sobolev functions; for
coordinate-valued pairs, $\|\cdot\|_{1,\mathrm{pair}}$ denotes the
integral of the sum of the coordinate absolute values. Consequently,
for the Sobolev and $L^1$ norms used below,
\[
 \|T(f+ig)\|\le\|Tf\|+\|Tg\|
 \le\|T\|(\|f\|+\|g\|)\le2\|T\|\|f+ig\|.
\]
All operator applications in this notation are thus applications
to the two real functions separately.

For $d,s\ge1$, $\Sym^s\R^d$ denotes the real vector space of
symmetric $s$-linear forms $(\R^d)^s\to\R$. The Euclidean inner
product identifies a vector $v\in\R^d$ with a linear functional;
we define $v^{\otimes s}\in\Sym^s\R^d$ by
\[
 v^{\otimes s}[h_1,\ldots,h_s]
     =\prod_{j=1}^s\langle v,h_j\rangle.
\]
If $e_1,\ldots,e_d$ is the standard basis, the coordinates
\[
 A_\alpha=A[\underbrace{e_1,\ldots,e_1}_{\alpha_1},
              \ldots,\underbrace{e_d,\ldots,e_d}_{\alpha_d}]
 \qquad(|\alpha|=s)
\]
determine $A\in\Sym^s\R^d$. We equip this space with
$|A|_1=\sum_{|\alpha|=s}|A_\alpha|$ and its dual with the corresponding
coordinate $\ell^\infty$ norm. For paired real tensors $A+iB$,
the Fourier notation uses
$|A+iB|_1=\sum_{|\alpha|=s}(A_\alpha^2+B_\alpha^2)^{1/2}$. We use $\mathcal L(V,W)$ for the space
of bounded linear operators from $V$ to $W$.
For $f\in C^s(\R^d;\R)$,
\[
 D^sf(x)[h_1,\ldots,h_s]
 =\sum_{(i_1,\ldots,i_s)\in\{1,\ldots,d\}^s}
      \partial_{i_1}\cdots\partial_{i_s}f(x)
      \prod_{j=1}^s(h_j)_{i_j}.
\]
For $f\in L^1_{\mathrm{loc}}(\R^d;\R)$ the same object is the
$\Sym^s\R^d$-valued distribution determined by
\[
 \langle D^sf,\psi\rangle[h_1,\ldots,h_s]
   =(-1)^s\int_{\R^d}f\,
          (h_1\cdot\nabla)\cdots(h_s\cdot\nabla)\psi\,dx
 \qquad(\psi\in C_c^\infty(\R^d)).
\]
In the preceding coordinates, $(D^sf)_\alpha=D^\alpha f$ and
$(v^{\otimes s})_\alpha=v^\alpha=\prod_{j=1}^dv_j^{\alpha_j}$.
In particular,
$D^s:W^{s,1}(\R^d;\R)\to L^1(\R^d;\Sym^s\R^d)$ is bounded.
We write $\mathcal P_s(\R^d)$ for the real homogeneous polynomials
of degree $s$. The map
$q\mapsto[\xi\mapsto q(\xi^{\otimes s})]$ identifies
$(\Sym^s\R^d)^*$ with $\mathcal P_s(\R^d)$.

The signed rank-one cone is
\[
 \mathcal C_{d,s}
    =\{a v^{\otimes s}:a\in\R,\ v\in\R^d\}
       \subset\Sym^s\R^d.
\]
It is closed. To verify this, write each nonzero tensor in the form
$a v^{\otimes s}$ with $|v|=1$. Some coordinate satisfies
$|v_i|\ge d^{-1/2}$, so $|v^{\otimes s}|_1\ge d^{-s/2}$.
For a convergent sequence $a_jv_j^{\otimes s}$ the scalars $a_j$ are
therefore bounded. A subsequence of $(a_j,v_j)$ converges in
$\R\times S^{d-1}$, and its limit represents the limiting tensor.
Zero terms cause no difficulty since $0\in\mathcal C_{d,s}$.

For a locally compact separable metric space $Z$, let $\mathcal B(Z)$
be its Borel $\sigma$-algebra. If $V$ is a finite-dimensional real
normed space, $\M(Z;V)$ denotes the regular, countably additive maps
$\mu:\mathcal B(Z)\to V$ of finite total variation. Thus
$\M(Z)=\M(Z;\R)$ consists of finite signed measures; a finite positive
measure takes values in $[0,\infty)$. For $\mu\in\M(Z;V)$,
\[
 |\mu|(B)=\sup\left\{\sum_{j=1}^N|\mu(B_j)|_V:
       B=\bigsqcup_{j=1}^N B_j,\quad
       B_j\in\mathcal B(Z),\quad N\ge1\right\},
 \qquad \|\mu\|_{\M}=|\mu|(Z).
\]
For $V=\Sym^s\R^d$ with the coordinate norm fixed above,
$|\mu|=\sum_{|\alpha|=s}|\mu_\alpha|$.
The pairing with $v\in C_0(Z;V^*)$ is
$\langle\mu,v\rangle=\int_Z v\cdot d\mu$; weak-star convergence in
$\M(Z;V)$ refers to this duality. For a Borel map $F:Z\to Z'$,
the pushforward is $F_\#\mu(B)=\mu(F^{-1}(B))$, and the restriction
to $B\in\mathcal B(Z)$ is $\mu|_B(A)=\mu(A\cap B)$.
The measure $\delta_z$ is the unit point mass at $z$.
For a positive $\sigma$-finite measure $\tau$, the notation
$\mu\ll\tau$ means $|\mu|\ll\tau$; the vector density $d\mu/d\tau$
is taken coordinatewise. We use Borel versions of these densities.
In particular $\mu=p|\mu|$, where $p:Z\to V$ is Borel and
$|p|_V=1$ for $|\mu|$-almost every point.
The notation $\mu^s$ always refers to the singular part relative to
the specified positive reference measure.

We use Borel kernels before completing any base measure. If $S$ is
a standard Borel space, a kernel $s\mapsto\kappa_s\in\M(Z;V)$
is Borel when $s\mapsto\kappa_s(B)$ is Borel for every
$B\in\mathcal B(Z)$. Equivalently, all pairings
$s\mapsto\langle\kappa_s,v\rangle$, $v\in C_0(Z;V^*)$, are Borel;
this is also measurability for the weak-star Borel structure on
$\M(Z;V)$. Indeed, a countable dense family of continuous tests
determines the weak-star topology on each norm-bounded ball and
the norm is the supremum of a countable family of such pairings.
Bounded pointwise approximation and the monotone class theorem then
give measurability of evaluations on all Borel sets.
The variation $s\mapsto|\kappa_s|$ is a positive Borel kernel:
if $(v_j)$ is dense in the unit ball of $C_0(Z;V^*)$, then
\[
 \int_Z\psi\,d|\kappa_s|
 =\sup_{j\ge1}\int_Z\psi v_j\cdot d\kappa_s
 \qquad(0\le\psi\in C_c(Z)).
\]
The variation formula and uniform approximation justify the equality,
and the right side is a countable supremum of Borel functions.
Consequently the coordinate Jordan parts
$\kappa_{s,a}^{\pm}=(|\kappa_{s,a}|\pm\kappa_{s,a})/2$
are Borel kernels as well.

For a positive Borel kernel, integration of a nonnegative Borel
function $f:S\times Z\to[0,\infty]$ gives a Borel map
$s\mapsto\int_Z f(s,z)\,d\kappa_s(z)$. This follows first for
rectangle indicators, then for bounded Borel functions by a monotone
class argument, and finally by monotone convergence; see
\cite[Lemma~3.1 in the arXiv version]{bogachev-malofeev}.
Coordinate Jordan decomposition gives the corresponding assertion
for signed and vector kernels whenever the integral against
$|\kappa_s|$ is finite. Thus a jointly Borel restriction set may
depend on the parameter. In particular, if $Z$ is a metric space,
\begin{equation}\label{eq:kernel-evaluation}
 (s,z)\longmapsto\kappa_s(\{z\})
 =\lim_{j\to\infty}\int_Z
       \mathbf1_{\{d(z,x)<1/j\}}\,d\kappa_s(x)
\end{equation}
is Borel. The same holds for $|\kappa_s|(\{z\})$; continuity from
above applies because each fibre has finite variation.

Suppose also that $S$ is locally compact and separable, $\tau$ is a
positive $\sigma$-finite Borel measure on $S$, and
$\int_S|\kappa_s|(Z)\,d\tau(s)<\infty$. The notation
$\eta(dz,ds)=\kappa_s(dz)\,\tau(ds)$ denotes the finite vector
measure on $\mathcal B(Z\times S)$ defined by
\begin{equation}\label{eq:kernel-product}
 \eta(B)=\int_S\kappa_s(B_s)\,d\tau(s),\qquad
 |\eta|(B)=\int_S|\kappa_s|(B_s)\,d\tau(s),
 \quad B_s=\{z:(z,s)\in B\}.
\end{equation}
For completeness, denote the positive measure on the right by $\nu$.
The integral defining $\eta$ is countably additive by dominated
convergence, and $|\eta|\le\nu$. Write $\eta=p\nu$ with a Borel
density chosen to satisfy $|p|_V\le1$ everywhere. For a countable
determining family of tests on $Z$, equality
of the integrals over every Borel subset of $S$ implies
$\kappa_s=p(\cdot,s)|\kappa_s|$ for $\tau$-almost every $s$.
The extension from this family to all continuous tests uses finite
fibre variation. Hence $|p(\cdot,s)|_V=1$ for
$|\kappa_s|$-almost every point on almost every fibre; Tonelli gives
$|p|_V=1$ $\nu$-almost everywhere and proves $|\eta|=\nu$.
The same countable-test argument proves uniqueness of integrable
kernels representing a given product measure, up to a single
$\tau$-null set. Integrals against such product measures may therefore
be evaluated fibrewise for every bounded Borel test.

Lebesgue measures are denoted by $dx,dy,dt$ in their respective
variables; $L^p$ spaces are unchanged if these Borel measures are
completed. Whenever a pointwise construction is needed, we choose a
Borel representative of a Lebesgue-measurable function or map into a
standard Borel space. On $S^{n-1}$ we use normalized surface measure
$d\omega$, on $O(n)$ Haar probability measure $dU$, and on
$\T^n=(\R/2\pi\mathbb Z)^n$ Haar probability measure.
Constants denoted by $C$ may change from line to line and may depend
on the fixed dimensions and derivative orders; additional dependencies
are indicated when relevant to a limiting argument.

We use Ornstein's theorem in the following form
\cite{ornstein,ksw}. Let $B,A_1,\ldots,A_N$ be real homogeneous
constant-coefficient differential operators on $\R^n$ of the same
positive order. Then
\[
 \|Bf\|_{L^1(\R^n)}
       \le C\sum_{j=1}^N\|A_jf\|_{L^1(\R^n)}
       \quad(f\in C_c^\infty(\R^n;\R))
 \quad\Longrightarrow\quad
 B\in\operatorname{span}_{\R}\{A_1,\ldots,A_N\}.
\]
For a real polynomial $p(\xi)=\sum_\alpha a_\alpha\xi^\alpha$,
$p(D)=\sum_\alpha a_\alpha D^\alpha$ is the corresponding operator,
whose Fourier multiplier on $e_\xi$ is $p(i\xi)$.
The proof below first uses Ornstein's theorem to obtain polynomial
dependence on the direction of oscillation. A second application shows
that an operator between symmetric tensor spaces, extracted from an
atomic fibre, is injective. The singular part of a scalar derivative
forces this operator to preserve the rank-one cone.

\section{Directional measures}\label{sec:ridge}

Throughout this section, $n\ge2$, $O\subset\R^n$ is a bounded open cube, and
$J:X_{n,k}\to W^{u,1}(Y)$ is a bounded real linear operator. Set
$V=\Sym^u\R^m$ and
$A=D^uJ:X_{n,k}\to L^1(Y;V)$.

\begin{proposition}\label{prop:ridge}
For each $\theta\in S^{n-1}$ there is a measure
$\mu_\theta\in\M(O\times Y;V)$ with a disintegration
$\mu_\theta(dx,dy)=\mu_{\theta,y}(dx)\,dy$, where the kernels
$\mu_{\theta,y}\in\M(O;V)$ are jointly Borel measurable in $(\theta,y)$
with respect to the weak-star Borel structure. The total variation
has the disintegration $|\mu_\theta|(dx,dy)=|\mu_{\theta,y}|(dx)\,dy$.
For every Borel set $H\subset O$,
\begin{equation}\label{eq:ridge-marginals}
 |\mu_\theta|(H\times Y)\le C\|J\|\,|H|,
 \qquad
 \int_Y|\mu_{\theta,y}|(O)\,dy\le C\|J\|\,|O|.
\end{equation}
Moreover, $\mu_{-\theta}=(-1)^k\mu_\theta$, and for every
$h\in C_c^\infty(O;\R)$ and every $\theta\in S^{n-1}$,
\begin{equation}\label{eq:ridge}
 \lim_{r\to\infty}
 \left\|A\left(\frac{h e_{r\theta}}{(ir)^k}\right)
       -\int_O h(x)e^{ir\theta\cdot x}\,d\mu_{\theta,\cdot}(x)
 \right\|_{1,\mathrm{pair}}=0.
\end{equation}
For fixed $h$, the norms in \eqref{eq:ridge} are bounded uniformly in
$\theta$ and $r\ge1$.

For each $h\in C_c^\infty(O;\R)$ there is a jointly Borel kernel
$(\theta,t)\mapsto\nu^h_{\theta,t}\in\M(Y;V)$ such that, for every
$\theta\in S^{n-1}$, the pushforward of $h\mu_\theta$ under
$(x,y)\mapsto(\theta\cdot x,y)$ has the form
\begin{equation}\label{eq:ridge-singular}
 dt\,\nu^h_{\theta,t}(dy).
\end{equation}
For each fixed $\theta$ and $dt$-almost every $t\in\R$, there are a bounded sequence
$(w_j)\subset W^{u,1}(Y)$ of real functions and a measure $G\in\M(Y;V)$
such that $(D^uw_j)\,dy\overset{*}{\rightharpoonup}G$ and
$\nu^h_{\theta,t}=G^s$, where $G^s$ is the part of $G$ singular with
respect to $dy$.
\end{proposition}

\begin{proof}
For $\theta\in S^{n-1}$ define $\pi_\theta:\R^n\to\R$ by
$\pi_\theta(x)=\theta\cdot x$. Choose $M>\sup_{x\in\overline O}|x|$
and set $I=(-M,M)$. For $t\in\R$, let $\sigma_{\theta,t}$ be the
finite positive Borel measure on $O$ given by
\[
 \sigma_{\theta,t}(B)=\mathcal H^{n-1}(B\cap\pi_\theta^{-1}(\{t\}))
 \qquad(B\in\mathcal B(O)).
\]
Fix $h\in C_c^\infty(O;\R)$ and write
$H_\theta(t)=\int_O|h|\,d\sigma_{\theta,t}$ and
$c_\theta=\sum_{|\alpha|=k}|\theta^\alpha|$. For $p\in C^k(\overline I)$,
\[
 D^\alpha(h\,p\circ\pi_\theta)
 =\sum_{\beta\le\alpha}\binom{\alpha}{\beta}
 D^{\alpha-\beta}h\,\theta^\beta(p^{(|\beta|)}\circ\pi_\theta),
 \qquad |\alpha|\le k.
\]
Since $|\nabla\pi_\theta|=1$, the coarea formula gives, for any
$q\in L^1(I)$ and $\psi\in C_c(O)$,
\[
 \int_O |\psi|\,|q\circ\pi_\theta|\,dx
 =\int_I |q(t)|\int_O|\psi|\,d\sigma_{\theta,t}\,dt
 \le \|\psi\|_\infty |B^{n-1}(0,M)|\,\|q\|_{L^1(I)}.
\]
Here $B^{n-1}(0,M)$ is the Euclidean ball in $\R^{n-1}$; every
section of $B(0,M)\subset\R^n$ has $(n-1)$-dimensional volume at
most $|B^{n-1}(0,M)|$. Coarea also shows that $\psi(q\circ\pi_\theta)$
depends only on the $dt$-equivalence class of $q$. In the derivative
formula the only terms involving
$p^{(k)}$ have $\beta=\alpha$ and $|\alpha|=k$. Applying coarea to these
terms without estimating $H_\theta$ by its supremum gives
\begin{equation}\label{eq:ridge-pullback}
 N_{n,k}(h\,p\circ\pi_\theta)
 \le C_{h,M,n,k}\sum_{l=0}^{k-1}\|p^{(l)}\|_{L^1(I)}
       +c_\theta\int_I |p^{(k)}(t)|H_\theta(t)\,dt.
\end{equation}
The estimate is uniform in $\theta$, and density in $W^{k,1}(I)$
extends it and the derivative formula to this space (coarea gives
convergence of each term in $L^1$).

For $a\in L^1(I)$, extended by zero to $\R$, put $p_a=E_k*a$, where
\[
 E_j(s)=\frac{\mathbf1_{(0,\infty)}(s)s^{j-1}
       +(-1)^j\mathbf1_{(-\infty,0)}(s)(-s)^{j-1}}{2(j-1)!}
 \qquad(j\ge1).
\]
In distributions $DE_j=E_{j-1}$ for $j>1$ and $DE_1=\delta_0$.
Since $a$ has compact support, differentiation commutes with convolution:
$p_a^{(j)}=E_{k-j}*a$ for $0\le j<k$ and $p_a^{(k)}=a$.
The kernels $E_{k-j}$ are bounded on $(-2M,2M)$, so
$\|p_a^{(j)}\|_{L^\infty(I)}\le C_{I,k}\|a\|_1$ for $j<k$.
Together with \eqref{eq:ridge-pullback} and the uniform bound on
$H_\theta$, it follows that
\[
 T_{\theta,h}:L^1(I)\longrightarrow L^1(Y;V),\qquad
 T_{\theta,h}a=A(h\,p_a\circ\pi_\theta),\qquad
 \|T_{\theta,h}\|\le C_{h,I,k,n}\|J\|.
\]
For smooth compactly supported $a$ the map $\theta\mapsto T_{\theta,h}a$
is continuous, by uniform convergence of the input derivatives on
$\operatorname{supp}h$. Approximation in $L^1(I)$ and the uniform norm
bound give continuity for all $a$.

We shall use the following representation for operator families. Let
$U\subset\R^d$ be a bounded open cube or interval, let $\Gamma$ be a
finite set, and give $W=\R^\Gamma$ its coordinate $\ell^1$ norm. Suppose
that $\Theta$ is a standard Borel space and
$S_\theta:L^1(U;\R)\to L^1(Y;W)$, $\theta\in\Theta$, are bounded real
linear operators, uniformly in $\theta$, and that
$\theta\mapsto\langle S_\theta q,v\rangle$ is Borel for every
$q\in C_0(U)$ and $v\in C_0(Y;W^*)$. For fixed $\theta$, apply
Kalton's representation theorem
\cite[Theorem~3.1(b), $p=1$]{kalton} with compact source $\overline U$,
source probability $dx/|U|$, and target
$(Y\times\Gamma,\mathcal B(Y)\otimes2^\Gamma,dy\otimes\#)$, where $\#$
is counting measure. The coordinate identification
$L^1(Y;W)=L^1(Y\times\Gamma)$ is isometric. The source normalization
multiplies the operator norm by $|U|$, and this factor cancels in
Kalton's variation estimate. As $|\partial U|=0$, the resulting
measures give no mass to $\partial U$ for $dy$-almost every $y$ and
can be restricted to $U$. Combining the finitely many coordinate
kernels gives a Borel kernel $y\mapsto\kappa_{\theta,y}\in\M(U;W)$ with
\[
 S_\theta q(y)=\int_Uq\,d\kappa_{\theta,y}\quad(dy\text{-a.e. }y),
 \qquad
 \int_Y|\kappa_{\theta,y}|(H)\,dy\le\|S_\theta\|\,|H|
 \quad(H\in\mathcal B(U)).
\]
The representation holds for each $q\in L^1(U)$, with its exceptional
set allowed to depend on $q$; the variation estimate makes the integral
independent of the chosen representative of $q$. At this stage no
measurable choice of these kernels in $\theta$ is required.

The integrable kernel defines a finite $W$-valued Borel measure
$\eta_\theta$ on $U\times Y$ by
$\eta_\theta(E)=\int_Y\kappa_{\theta,y}(E_y)\,dy$, where
$E_y=\{x:(x,y)\in E\}$. It is uniquely characterized by
\begin{equation}\label{eq:ridge-representation}
 \begin{gathered}
 \eta_\theta(H\times B)=\int_B S_\theta\mathbf1_H\,dy
       \qquad(H\in\mathcal B(U),\ B\in\mathcal B(Y)),\\
 |\eta_\theta|(H\times Y)\le\|S_\theta\|\,|H|,\qquad
 (\operatorname{pr}_Y)_\#|\eta_\theta|\ll dy.
 \end{gathered}
\end{equation}
By \eqref{eq:kernel-product}, its variation is
$|\kappa_{\theta,y}|(dx)\,dy$, so both marginal assertions follow
from the preceding estimate and kernel integrability. Uniqueness
follows coordinatewise from the uniqueness theorem for finite signed
measures on the Borel $\sigma$-algebra, generated by rectangles.
Product tests satisfy
$\langle\eta_\theta,q\otimes v\rangle=\langle S_\theta q,v\rangle$.
Their finite linear combinations are uniformly dense in
$C_0(U\times Y;W^*)$, and
$|\eta_\theta|(U\times Y)\le |U|\sup_\theta\|S_\theta\|$.
Consequently $\theta\mapsto\eta_\theta$ is weak-star Borel. The
kernel facts stated above show that its coordinate Jordan measures
$\tau_{\theta,\gamma}^{\pm}=(\eta_{\theta,\gamma})^\pm$ are Borel
kernels of finite positive measures on $U\times Y$.

For joint disintegration, fix one of the positive kernels
$\tau_\theta=\tau_{\theta,\gamma}^{\pm}$ and write
\[
 \beta_\theta^U=(\operatorname{pr}_U)_\#\tau_\theta,\qquad
 \beta_\theta^Y=(\operatorname{pr}_Y)_\#\tau_\theta.
\]
These are finite positive Borel kernels on $U$ and $Y$, respectively.
Since $\tau_\theta\le|\eta_\theta|$, their measures are absolutely
continuous with respect to $dx$ and $dy$ for each $\theta$.
For $Z=U,Y$ let $\ell_Z$ denote the corresponding Lebesgue measure
and put $B_Z(z,r)=B(z,r)\cap Z$, where $B(z,r)$ is the Euclidean
radius-$r$ ball. Define
\[
 r_\theta^Z(z)=\lim_{j\to\infty}
     \frac{\beta_\theta^Z(B_Z(z,1/j))}{\ell_Z(B_Z(z,1/j))},
 \qquad z\in Z,
\]
with value zero when no finite limit exists. The denominators are
positive, and the numerators are Borel in $(\theta,z)$ by integration
of the Borel ball indicator against $\beta_\theta^Z$. Thus $r^Z$ is
Borel; Lebesgue differentiation gives
$\beta_\theta^Z=r_\theta^Z\,\ell_Z$ for every $\theta$.

Normalize $\tau_\theta$ by its total mass when that mass is positive,
and use a fixed point mass on $U\times Y$ otherwise. This gives a
Borel map into the probability measures on the Polish space $U\times Y$:
its evaluations on all Borel sets are Borel, which characterizes
measurability for the Borel structure of weak convergence.
The parameter-dependent disintegration theorem
\cite[Corollary~3.6 in the arXiv version]{bogachev-malofeev}, applied
to the two coordinate projections, supplies jointly Borel probability
kernels $P_{\theta,x}\in\mathcal P(Y)$ and
$R_{\theta,y}\in\mathcal P(U)$ such that
\[
 \tau_\theta(dx,dy)
   =r_\theta^U(x)\,dx\,P_{\theta,x}(dy)
   =r_\theta^Y(y)\,R_{\theta,y}(dx)\,dy.
\]
Here $\mathcal P(Z)$ denotes Borel probability measures with the Borel
structure of weak convergence. The theorem applies because the
factors are Polish and the normalized measure is Borel in $\theta$;
its conclusion is joint Borel measurability in the parameter and
base variable. On zero-mass parameters both displayed densities vanish
almost everywhere, so the auxiliary point mass has no effect.

Perform this construction for every $\gamma\in\Gamma$ and both signs.
Restoring these indices, define the signed coordinate kernels by
\[
 \begin{aligned}
 G_{\theta,x,\gamma}
  &=r_{\theta,\gamma}^{U,+}(x)P_{\theta,\gamma,x}^+
    -r_{\theta,\gamma}^{U,-}(x)P_{\theta,\gamma,x}^-,\\
 \kappa_{\theta,y,\gamma}
  &=r_{\theta,\gamma}^{Y,+}(y)R_{\theta,\gamma,y}^+
    -r_{\theta,\gamma}^{Y,-}(y)R_{\theta,\gamma,y}^-.
 \end{aligned}
\]
They give jointly Borel maps
$(\theta,x)\mapsto G_{\theta,x}\in\M(Y;W)$ and
$(\theta,y)\mapsto\kappa_{\theta,y}\in\M(U;W)$ satisfying
\[
 \eta_\theta(dx,dy)=dx\,G_{\theta,x}(dy)
                 =\kappa_{\theta,y}(dx)\,dy.
\]
For fixed $\theta,\gamma$, the two Jordan measures of
$\eta_{\theta,\gamma}$ are carried by disjoint Borel sets in $U\times Y$.
Their positive disintegrations are carried by the corresponding
disjoint sections for almost every base point: integrate the mass of
the complementary sections, whose integral is zero. Hence the
coordinate differences are Jordan decompositions almost everywhere.
Summing coordinate variations and using
\eqref{eq:ridge-representation} gives
\[
 |\eta_\theta|(dx,dy)=dx\,|G_{\theta,x}|(dy)
                    =|\kappa_{\theta,y}|(dx)\,dy,\qquad
 |G_{\theta,x}|(Y)\le\|S_\theta\|\quad(dx\text{-a.e. }x).
\]
The exceptional sets may depend on $\theta$; the kernels themselves
are defined and jointly Borel on the full product. Finally, for every
$q\in L^1(U)$,
\[
 (S_\theta q)\,dy=\int_U q(x)G_{\theta,x}\,dx,\qquad
 \int_U|q(x)|\,|G_{\theta,x}|(Y)\,dx
       \le\|S_\theta\|\,\|q\|_1.
\]
The measure integral is defined on a Borel set $B\subset Y$ by
$\int_Uq(x)G_{\theta,x}(B)\,dx$; the displayed bound proves finite
variation and justifies extension of the rectangle identity from
simple $q$ to all $L^1$ inputs. The analogous representation by
$\kappa_{\theta,y}$ follows in the same way.

Apply this representation to $T_{\theta,h}$ on $I$, with
$\Gamma=\{\gamma\in\mathbb N_0^m:|\gamma|=u\}$ and the coordinate
identification $V=\R^\Gamma$. The continuity proved above verifies
the parameter assumption. Denote the resulting jointly Borel kernel
relative to $dt$ by $G_{\theta,h}(t)\in\M(Y;V)$. Then
\begin{equation}\label{eq:ridge-columns}
 (T_{\theta,h}a)\,dy=\int_I a(t)G_{\theta,h}(t)\,dt,
 \qquad |G_{\theta,h}(t)|(Y)\le\|T_{\theta,h}\|\quad(dt\text{-a.e.}).
\end{equation}
Choose an even, nonnegative $\rho\in C_c^\infty(-1,1)$ of integral one.
For $\epsilon>0$ put $\rho_\epsilon(s)=\epsilon^{-1}\rho(s/\epsilon)$,
$F_\epsilon=E_k*\rho_\epsilon$, and
$G_{\theta,h,\epsilon}(t)=A(hF_\epsilon(\pi_\theta-t))\,dy\in\M(Y;V)$.
For each fixed $\epsilon$ this measure depends continuously on
$(\theta,t)\in S^{n-1}\times I$ in total variation, since its input
depends continuously on these parameters in $X_{n,k}$.
If $\epsilon<\operatorname{dist}(t,\partial I)$, then
\[
 G_{\theta,h,\epsilon}(t)
       =(T_{\theta,h}\rho_\epsilon(\cdot-t))\,dy,\qquad
 |G_{\theta,h,\epsilon}(t)|(Y)\le\|T_{\theta,h}\|.
\]
For $v\in C_0(Y;V^*)$, let
$b_v(t)=\langle G_{\theta,h}(t),v\rangle$, extended by zero off $I$.
Equation~\eqref{eq:ridge-columns} and the evenness of $\rho$ give
$\langle G_{\theta,h,\epsilon}(t),v\rangle=(\rho_\epsilon*b_v)(t)$
whenever the preceding support condition holds. Fix $\theta$ and a
countable norm-dense set $\{v_j:j\ge1\}$ in $C_0(Y;V^*)$.
The functions $b_{v_j}$ belong to $L^\infty(I)$; hence there is a
common set of full $dt$-measure on which they all have their stated
values as Lebesgue limits and
$|G_{\theta,h}(t)|(Y)\le\|T_{\theta,h}\|$. At each such $t$, convergence
of the pairings for $v_j$ and the estimate
\[
 \big|\langle G_{\theta,h,\epsilon}(t)-G_{\theta,h}(t),v-v_j\rangle\big|
 \le2\|T_{\theta,h}\|\,\|v-v_j\|_\infty
\]
extend convergence to every $v\in C_0(Y;V^*)$. Thus
$G_{\theta,h,\epsilon}(t)\overset{*}{\rightharpoonup}G_{\theta,h}(t)$
as $\epsilon\downarrow0$, for $dt$-almost every $t$ at each fixed
$\theta$. Joint measurability comes from the preceding disintegration.

For each $(\theta,t)$ take the Lebesgue decomposition of
$G_{\theta,h}(t)$ relative to the positive measure $dy$. Its absolutely
continuous density has the jointly Borel representative
\[
 g_{\theta,h}(t,y)=\lim_{j\to\infty}
   \frac{G_{\theta,h}(t)(B(y,1/j))}{|B(y,1/j)|},
\]
with value zero where the finite vector limit does not exist. The Euclidean
ball indicator is Borel in
$(y,z)$, so kernel integration makes every ball average Borel in
$(\theta,t,y)$, and the finite-limit set is Borel. By differentiation
of finite signed measures, for every $(\theta,t)$ this formula equals
$d(G_{\theta,h}(t))^a/dy$ for $dy$-almost every $y$. Consequently
\[
 \nu^h_{\theta,t}(B)=G_{\theta,h}(t)(B)-\int_Bg_{\theta,h}(t,y)\,dy
 \qquad(B\in\mathcal B(Y))
\]
defines a jointly Borel $V$-valued measure kernel, singular with
respect to $dy$ for each $(\theta,t)$. In particular,
\[
 \int_I\int_Y|g_{\theta,h}(t,y)|_1\,dy\,dt
       \le\int_I|G_{\theta,h}(t)|(Y)\,dt
       \le |I|\,\|T_{\theta,h}\|.
\]
Joint Borel measurability and this bound make
$t\mapsto g_{\theta,h}(t,\cdot)$ a Bochner-integrable map into
$L^1(Y;V)$ for every fixed $\theta$.

For the trace estimate fix $t\in I$ and suppose
$G_{\theta,h,1/j}(t)\overset{*}{\rightharpoonup}G$, where $G$ is any
such limit, not necessarily the chosen kernel value. Write
$f_\epsilon=hF_\epsilon(\pi_\theta-t)$. Subtracting the absolutely
continuous measure $Af_\delta\,dy$ and using weak-star lower
semicontinuity, for each fixed $\delta>0$ we obtain
\[
 |G^s|(Y)\le |G-Af_\delta\,dy|(Y)
 \le\|J\|\liminf_{j\to\infty}N_{n,k}(f_{1/j}-f_\delta).
\]
Apply \eqref{eq:ridge-pullback} to $p(s)=(F_\epsilon-F_\delta)(s-t)$:
\[
 N_{n,k}(f_\epsilon-f_\delta)
 \le C_{h,M,n,k}\sum_{l=0}^{k-1}
       \|F_\epsilon^{(l)}-F_\delta^{(l)}\|_{L^1(-2M,2M)}
 +c_\theta\int_\R (\rho_\epsilon+\rho_\delta)(s)H_\theta(t+s)\,ds.
\]
Here $F_\epsilon^{(k)}=\rho_\epsilon$, and for $l<k$ one has
$F_\epsilon^{(l)}=E_{k-l}*\rho_\epsilon\to E_{k-l}$ in $L^1_{\rm loc}(\R)$.
The function $H_\theta$ is continuous by dominated convergence in
$x=t\theta+z$, $z\in\theta^\perp$, using the zero extension of $h$.
Letting first $\epsilon=1/j\to0$ and then $\delta\downarrow0$ yields
\begin{equation}\label{eq:ridge-slice}
 |G^s|(Y)\le 2\|J\|c_\theta H_\theta(t)
 \le C_{n,k}\|J\|\int_O |h|\,d\sigma_{\theta,t}.
\end{equation}
In particular this bounds $|\nu^h_{\theta,t}|(Y)$ for $dt$-a.e. $t$
at each fixed $\theta$.

For $b\in C^\infty(\overline I;\R)$ put $h_b=h(b\circ\pi_\theta)$.
Fix $\theta$ and discard the union of the two $dt$-null sets where
the approximants for $h_b$ and $h$ fail to converge. At a remaining
$t$, their difference converges to
$G_{\theta,h_b}(t)-b(t)G_{\theta,h}(t)$. Uniqueness of Lebesgue
decomposition makes its singular part
$\nu^{h_b}_{\theta,t}-b(t)\nu^h_{\theta,t}$. The corresponding
input $h_b-b(t)h$ vanishes on $\pi_\theta^{-1}(\{t\})$. Applying
\eqref{eq:ridge-slice} to this difference limit therefore gives
\begin{equation}\label{eq:ridge-trace}
 \nu^{h_b}_{\theta,t}=b(t)\nu^h_{\theta,t}
 \qquad\text{for Lebesgue-a.e. }t\in I.
\end{equation}
Taking $a=\mathbf1_I$ in \eqref{eq:ridge-columns}, define
\[
 L_\theta:C_c^\infty(O;\R)\longrightarrow L^1(Y;V),\qquad
 L_\theta h=T_{\theta,h}\mathbf1_I-\int_I g_{\theta,h}(t,\cdot)\,dt,
\]
where the last integral is the Bochner integral just justified.
Then $(L_\theta h)\,dy=\int_I\nu^h_{\theta,t}\,dt$ and, by coarea and
\eqref{eq:ridge-slice},
\[
 \|L_\theta h\|_{L^1(Y;V)}\le\int_I|\nu^h_{\theta,t}|(Y)\,dt
 \le C_{n,k}\|J\|\,\|h\|_{L^1(O)}.
\]
For fixed $h_1,h_2$ and real scalars $a_1,a_2$, intersect the three
full-measure convergence sets for $h_1,h_2,a_1h_1+a_2h_2$.
Linearity of the approximants and uniqueness of Lebesgue
decomposition give linearity of the singular parts there; their
integrals prove linearity of $L_\theta$. Density of
$C_c^\infty(O;\R)$ in $L^1(O;\R)$ therefore gives a unique bounded
real linear extension $L_\theta:L^1(O;\R)\to L^1(Y;V)$, with the
same uniform norm bound.

For smooth $h$ and $v\in C_0(Y;V^*)$,
$\langle L_\theta h,v\rangle=\int_I\langle\nu^h_{\theta,t},v\rangle\,dt$
is Borel in $\theta$ by kernel integration. The uniform operator
bound and approximation of $h$ in $L^1(O)$ extend this conclusion
to every $h\in L^1(O)$.
Apply the representation above to $U=O$, $S_\theta=L_\theta$, and denote
its measure by $\mu_\theta$. This gives the asserted disintegrations,
joint Borel measurability and \eqref{eq:ridge-marginals}. Moreover,
\[
 \int_{O\times Y}q(x)v(y)\cdot d\mu_\theta(x,y)
 =\int_Y v(y)\cdot L_\theta q(y)\,dy
\]
for bounded Borel $q:O\to\R$ and $v\in C_0(Y;V^*)$.

Let $F_\theta:O\times Y\to I\times Y$ be given by
$F_\theta(x,y)=(\pi_\theta(x),y)$. For smooth $b$ on $\overline I$
and $v\in C_0(Y;V^*)$, the representation and \eqref{eq:ridge-trace} give
\[
 \langle(F_\theta)_\#(h\mu_\theta),b\otimes v\rangle
 =\langle L_\theta h_b,v\rangle
 =\int_I b(t)\langle\nu^h_{\theta,t},v\rangle\,dt.
\]
Both sides are finite $V$-valued Borel measures on $I\times Y$:
the right side has variation at most $\int_I|\nu^h_{\theta,t}|(Y)\,dt$,
which is finite by \eqref{eq:ridge-slice} and coarea. Finite sums
of these product tests are dense in $C_0(I\times Y;V^*)$, so
the measures coincide. Extending $\nu^h_{\theta,t}=0$ off $I$
proves \eqref{eq:ridge-singular} on $\R\times Y$. For $dt$-a.e. $t\in I$ the sequence
$w_j=J(hF_{1/j}(\pi_\theta-t))$ is bounded by the input estimate with
$a=\rho_{1/j}(\cdot-t)$ for all sufficiently large $j$. By construction
$(D^uw_j)\,dy$ converges weak-star to $G_{\theta,h}(t)$ with singular part
$\nu^h_{\theta,t}$. Off $I$ use $w_j=0$.

For the oscillatory limit, apply \eqref{eq:ridge-columns} to the
real inputs $\cos(rt)\mathbf1_I(t)$ and $\sin(rt)\mathbf1_I(t)$
and combine the identities in the paired notation. Write
$a_r(t)=e^{irt}\mathbf1_I(t)$. The symmetric primitive
$p_{a_r}$ is the average of the two $k$-fold primitives with initial
values of orders $0,\ldots,k-1$ vanishing at $-M$ and $M$, respectively.
Subtracting the Taylor polynomials at these endpoints gives, on $I$,
\[
 p_{a_r}(s)=(ir)^{-k}e^{irs}-R_r(s),\qquad
 R_r(s)=\frac{1}{2(ir)^k}\sum_{b\in\{-M,M\}}e^{irb}
             \sum_{j=0}^{k-1}\frac{(ir)^j(s-b)^j}{j!}.
\]
Thus $\|R_r\|_{C^k(\overline I)}\le C_{I,k}/r$ for $r\ge1$.
Combining \eqref{eq:ridge-columns} and \eqref{eq:ridge-singular},
and testing the latter measure identity against $e^{irt}v(y)$,
gives the following identity of pairs of real $L^1(Y;V)$ functions:
\[
 A\left(\frac{h e_{r\theta}}{(ir)^k}\right)
 -\int_O h(x)e^{ir\theta\cdot x}\,d\mu_{\theta,\cdot}(x)
 =\int_I e^{irt}g_{\theta,h}(t,\cdot)\,dt+A(hR_r\circ\pi_\theta).
\]
By \eqref{eq:ridge-pullback} the last term is $O_{h,I,k,n}(\|J\|/r)$.
The cosine and sine parts of the first term tend to zero in
$L^1(Y;V)$ by the Bochner-valued Riemann--Lebesgue lemma
(the scalar lemma on simple functions extends by density in
$L^1(I;L^1(Y;V))$). Both terms are bounded in the paired norm
uniformly in $\theta$ and $r\ge1$, proving \eqref{eq:ridge}
and its uniform bound.

Finally, $E_k(-s)=(-1)^kE_k(s)$ and $\rho_\epsilon$ is even, so
$G_{-\theta,h,\epsilon}(-t)=(-1)^kG_{\theta,h,\epsilon}(t)$.
Taking weak-star limits and singular parts gives
$\nu^h_{-\theta,-t}=(-1)^k\nu^h_{\theta,t}$ for $dt$-a.e. $t$.
Integration over $I$ gives $L_{-\theta}=(-1)^kL_\theta$ by density,
and the rectangle identity gives $\mu_{-\theta}=(-1)^k\mu_\theta$.
\end{proof}

\begin{lemma}\label{lem:angular}
Let $n\ge2$ and $k\ge1$, and let $b:S^{n-1}\to\R$ be a bounded
Borel function satisfying $b(-a)=(-1)^kb(a)$ for surface-almost
every $a$. Write $e_\ell(\beta)=e^{i\ell\cdot\beta}$ for
$\ell\in\mathbb Z^n$ on $\T^n=(\R/2\pi\mathbb Z)^n$, equipped
with normalized Haar measure. Suppose that, for Haar-almost every
$U\in O(n)$ and every real trigonometric polynomial
$F=\sum_{\ell\in\mathbb Z^n}f_\ell e_\ell$,
\begin{equation}\label{eq:angular-test}
 \left\|\sum_{\ell\ne0}f_\ell i^k|\ell|^k
          b(U\ell/|\ell|)e_\ell\right\|_{L^1(\T^n)}
 \le C\sum_{|\alpha|=k}\|D^\alpha F\|_{L^1(\T^n)},
\end{equation}
where $C$ is independent of $U$ and $F$.
Then $b$ agrees surface-almost everywhere with the restriction of a
real homogeneous polynomial of degree $k$.
\end{lemma}

\begin{proof}
Let $d\omega$ be normalized surface measure on $S^{n-1}$, and let
$\mathcal P_d$ and $\mathcal H_d=\ker\Delta\cap\mathcal P_d$ denote the
spaces of real homogeneous polynomials and real homogeneous harmonic
polynomials of degree $d$ on $\R^n$, respectively. By the harmonic
decomposition \cite[Chapter~1, \S1.1]{dai-xu}, the restrictions of
$\mathcal H_d$ to the sphere are mutually orthogonal for distinct $d$,
have dense linear span in $L^2(d\omega)$, and satisfy
\[
 \mathcal P_k|_{S^{n-1}}
 =\bigoplus_{s=0}^{\lfloor k/2\rfloor}
     \mathcal H_{k-2s}|_{S^{n-1}}.
\]
Since $b(-a)=(-1)^kb(a)$ almost everywhere and each
$P\in\mathcal H_d$ has parity $(-1)^d$, the integral
$\int_{S^{n-1}}bP\,d\omega$ vanishes if $d\not\equiv k\pmod2$.
It therefore suffices to prove that it also vanishes for
$P\in\mathcal H_{k+2j}$, $j\ge1$.

Fix an integer $j\ge1$, $P\in\mathcal H_{k+2j}$ and $v\in S^{n-1}$.
With normalized Haar measure $dU$ on $O(n)$ define
\[
 Q_v(x)=\int_{O(n)}b(Uv)P(Ux)\,dU,\qquad x\in\R^n.
\]
Since $b$ is bounded and Borel and $P(U\,\cdot)\in\mathcal H_{k+2j}$
for every $U\in O(n)$ by orthogonal invariance of $\Delta$,
coefficientwise integration gives $Q_v\in\mathcal H_{k+2j}$.
For $a\in S^{n-1}$, the reflection in $(a-v)^\perp$ interchanges
$a$ and $v$ when $a\ne v$; when $a=v$, take the identity.
Right invariance of Haar measure thus gives
\[
 \int_{O(n)}b(Ua)P(Uv)\,dU=Q_v(a).
\]
Denote by $M_UF$ the polynomial inside the norm in
\eqref{eq:angular-test}. The parity assumption and countability of
the lattice give one Haar-full set of $U$ on which the coefficients
at opposite frequencies are conjugate. Thus $M_UF$ is real-valued
whenever $F$ is real. For a real trigonometric polynomial
$g=\sum_{\ell\in\mathbb Z^n}g_\ell e_\ell$, apply
\eqref{eq:angular-test} to $F=(-\Delta)^jg$. Integration of the
finite Fourier sum, using the preceding identity and homogeneity,
yields
\[
 \begin{aligned}
 \int_{O(n)}P(Uv)M_U((-\Delta)^jg)\,dU
 &=\sum_{\ell\ne0}g_\ell i^k|\ell|^{k+2j}
                  Q_v(\ell/|\ell|)e_\ell\\
 &=(-1)^j Q_v(D)g,
 \end{aligned}
\]
where the second equality uses $i^kQ_v(\ell)=(-1)^jQ_v(i\ell)$
and the fact that $Q_v(D)$ annihilates constants. By the triangle
inequality for the integral and \eqref{eq:angular-test},
\[
 \|Q_v(D)g\|_{L^1(\T^n)}
 \le C\|P\|_{C(S^{n-1})}\sum_{|\alpha|=k}
              \|D^\alpha(-\Delta)^jg\|_{L^1(\T^n)}.
\]
By density of real trigonometric polynomials in
$C^{k+2j}(\T^n;\R)$, this estimate holds for every smooth real
periodic $g$. Since all the operators are real, homogeneous and
of order $k+2j$, the periodic form of Ornstein's theorem
\cite[p.~901, (1.1)]{kw-bernstein} implies
\[
 Q_v(D)\in\operatorname{span}_{\R}
          \{D^\alpha(-\Delta)^j:|\alpha|=k\}.
\]
Equivalently, $Q_v\in |x|^{2j}\mathcal P_k$.
The uniqueness of the harmonic decomposition gives
$\mathcal H_{k+2j}\cap |x|^{2j}\mathcal P_k=\{0\}$, so $Q_v=0$.
As $Uv$ has distribution $d\omega$, evaluation at $v$ yields
\[
 0=Q_v(v)=\int_{S^{n-1}}b(a)P(a)\,d\omega(a).
\]
This proves the required orthogonality for all $j\ge1$ and
$P\in\mathcal H_{k+2j}$, and hence $b\in\mathcal P_k|_{S^{n-1}}$
as an element of $L^2(d\omega)$.
\end{proof}

\begin{proposition}\label{prop:tensor}
Let $J:W^{k,1}(\R^n)\to W^{u,1}(Y)$ be a bounded real linear
operator, and let $\phi:Y\to O$ be Lebesgue measurable. Write $d\omega$ for
normalized surface measure on $S^{n-1}$. There is a Borel map
\[
 Q:Y\longrightarrow\mathcal L(\Sym^k\R^n,\Sym^u\R^m)
\]
whose matrix coefficients are integrable with respect to $dy$, such that
\begin{equation}\label{eq:graph-section}
 \mu_{\theta,y}\big|_{\{x\in O:\,\theta\cdot(x-\phi(y))=0\}}
   =\bigl(Q(y)\theta^{\otimes k}\bigr)\delta_{\phi(y)}
\end{equation}
for $(d\omega\otimes dy)$-almost every $(\theta,y)$. For every
$\rho\in C_c^\infty(O;\R)$ and $c\in L^\infty(Y;\R)$,
\begin{equation}\label{eq:graph-average}
 \lim_{R\to\infty}\frac1R\int_R^{2R}\int_Y
 c(y)e^{-ir\theta\cdot\phi(y)}
 D^uJ\!\left(\frac{\rho e_{r\theta}}{(ir)^k}\right)(y)\,dy\,dr
 =\int_Y c(y)\rho(\phi(y))Q(y)\theta^{\otimes k}\,dy
\end{equation}
for $d\omega$-almost every $\theta$. Moreover, for $dy$-almost every
$y$,
\[
 Q(y)\xi^{\otimes k}\in\mathcal C_{m,u}\qquad(\xi\in\R^n).
\]
\end{proposition}

\begin{proof}
Choose a Borel representative of $\phi$, which changes none of the
assertions outside a $dy$-null set, and put $V=\Sym^u\R^m$. Define
\[
 \begin{aligned}
 \Pi_{\theta,y}&=\{x\in O:\theta\cdot(x-\phi(y))=0\},&
 H_{\theta,y}&=\mu_{\theta,y}|_{\Pi_{\theta,y}},\\
 \Sigma_\theta&=\{(x,y)\in O\times Y:x\in\Pi_{\theta,y}\},&
 H_\theta&=\mu_\theta|_{\Sigma_\theta}.
 \end{aligned}
\]
The set
$\{(\theta,x,y):\theta\cdot(x-\phi(y))=0\}\subset S^{n-1}\times O\times Y$
is Borel. The kernel integration rules in Section~\ref{sec:intro} apply
to its indicator: for every bounded Borel $f:O\times Y\to\R$,
\[
 \int_{O\times Y}f\,dH_\theta
 =\int_Y\int_O f(x,y)\mathbf1_{\{\theta\cdot(x-\phi(y))=0\}}
                  \,d\mu_{\theta,y}(x)\,dy.
\]
Thus $H_{\theta,y}\in\M(O;V)$ is a jointly Borel kernel,
$\theta\mapsto H_\theta$ is weak-star Borel, and
\[
 \begin{aligned}
 H_\theta(dx,dy)&=H_{\theta,y}(dx)\,dy,\\
 |H_\theta|(dx,dy)&=|H_{\theta,y}|(dx)\,dy
 =\mathbf1_{\Sigma_\theta}(x,y)|\mu_\theta|(dx,dy),
 \end{aligned}
\]
where the variation identity is \eqref{eq:kernel-product}.
Fix real $\rho,c$ as in the statement, with $c$ represented by a bounded
Borel function, and denote the inner integral in \eqref{eq:graph-average}
by $I_{\rho,c}(r,\theta)$. This is a continuous function of
$(r,\theta)\in[1,\infty)\times S^{n-1}$: the normalized Sobolev input
depends continuously on these parameters, and boundedness of $\phi$
makes the phase multiplier continuous in the $L^\infty(Y)$ norm.
By \eqref{eq:ridge}, for each $\theta$,
\[
 I_{\rho,c}(r,\theta)=\int_{O\times Y}c(y)\rho(x)
       e^{ir\theta\cdot(x-\phi(y))}\,d\mu_\theta(x,y)+o(1).
\]
Since $M_R(t)=R^{-1}\int_R^{2R}e^{irt}\,dr$ satisfies $M_R(0)=1$ and
$|M_R(t)|\le\min\{1,2/(R|t|)\}$ for $t\ne0$, dominated convergence
with respect to $|\mu_\theta|$ gives
\[
 \lim_{R\to\infty}\frac1R\int_R^{2R}I_{\rho,c}(r,\theta)\,dr
 =s_{\rho,c}(\theta),\qquad
 s_{\rho,c}(\theta)=\int_{O\times Y}\rho(x)c(y)\,dH_\theta(x,y).
\]
Here the average of the error tends to zero, being bounded in norm by
its supremum over $r\ge R$. The map $s_{\rho,c}:S^{n-1}\to V$ is Borel,
$|s_{\rho,c}|_1\le C\|J\||O|\|c\|_\infty\|\rho\|_\infty$ by
\eqref{eq:ridge-marginals}, and
$s_{\rho,c}(-\theta)=(-1)^ks_{\rho,c}(\theta)$ since
$\Sigma_{-\theta}=\Sigma_\theta$ and $\mu_{-\theta}=(-1)^k\mu_\theta$.

To apply Lemma~\ref{lem:angular}, let
$F=\sum_{\ell\in\Lambda} f_\ell e_\ell$ be a real mean-zero
trigonometric polynomial, with finite $\Lambda\subset\mathbb Z^n\setminus\{0\}$.
For $r\ge1$, $U\in O(n)$ and $\eta\in\T^n$, set
\[
 \begin{aligned}
 H_{r,U,\eta}(x)&=r^{-k}\rho(x)F(rU^{\mathsf T}x+\eta),\\
 (G_{r,U}F)(\beta)&=\int_Y c(y)
 [A H_{r,U,\eta}(y)]_{\eta=\beta-rU^{\mathsf T}\phi(y)}\,dy,
 \end{aligned}
\]
where $A=D^uJ$. Choose Borel representatives of both real components
of the finitely many Fourier coefficients of $A H_{r,U,\eta}$.
The substitution in $\eta$ is then well defined outside one
$dy$-null set. For fixed $y$ it is a translation
on the torus, and hence, with normalized Haar measure $d\eta$,
\[
 \|G_{r,U}F\|_{L^1(\T^n;V)}
 \le\|c\|_\infty\|A\|\int_{\T^n}N_{n,k}(H_{r,U,\eta})\,d\eta.
\]
With $(U\nabla)^\delta=\prod_{i=1}^n(\sum_{j=1}^nU_{ij}\partial_j)^{\delta_i}$,
the product and chain rules give, for $|\alpha|\le k$,
\[
 D^\alpha H_{r,U,\eta}(x)=\sum_{\delta\le\alpha}\binom\alpha\delta
 r^{|\delta|-k}D^{\alpha-\delta}\rho(x)
 [(U\nabla)^\delta F](rU^{\mathsf T}x+\eta).
\]
Integrating in $\eta$ removes the translation; expanding $(U\nabla)^\delta$
and using $|U_{ij}|\le1$ bounds its $L^1$ norm on $F$ by
$C_{n,k}\sum_{|\alpha'|=|\delta|}\|D^{\alpha'}F\|_1$. Thus
\[
 \|G_{r,U}F\|_{L^1(\T^n;V)}\le C_{A,c,\rho,n,k}
 \sum_{j=0}^k r^{j-k}\sum_{|\alpha|=j}\|D^\alpha F\|_1,
\]
uniformly in $r,U,F$. For $\ell\in\Lambda$, put $\theta_\ell=U\ell/|\ell|$.
The substitution in $\eta$ contributes $e^{-irU\ell\cdot\phi(y)}$ to the
$\ell$th mode; since $r^{-k}=(i|\ell|)^k/(ir|\ell|)^k$, its coefficient is
\[
 \widehat{G_{r,U}F}(\ell)=f_\ell(i|\ell|)^k
 I_{\rho,c}(r|\ell|,\theta_\ell).
\]
Averaging over $[R,2R]$ and changing variables $t=r|\ell|$ shows that
this coefficient tends to $f_\ell(i|\ell|)^ks_{\rho,c}(\theta_\ell)$.
The spectrum is finite, so the averaged polynomials converge uniformly.
The terms with $j<k$ in the norm estimate vanish after averaging, giving
\[
 \left\|\sum_{\ell\in\Lambda}f_\ell(i|\ell|)^k
 s_{\rho,c}(\theta_\ell)e_\ell\right\|_{L^1(\T^n;V)}
 \le C_{A,c,\rho,n,k}\sum_{|\alpha|=k}\|D^\alpha F\|_1.
\]
Subtracting the mean extends this estimate to every real trigonometric
polynomial (the multiplier at zero is zero). Lemma~\ref{lem:angular}
shows that each coordinate of $s_{\rho,c}$ belongs to $V_k$ as an
a.e. class, where
$V_k=\mathcal P_k(\R^n)|_{S^{n-1}}$ and $\mathcal P_k(\R^n)$ is the space
of real homogeneous polynomials of degree $k$.

Let $p_1,\ldots,p_N$ be a real orthonormal basis of $V_k$ in
$L^2(d\omega)$ and put
\[
 \Lambda_a(B)=\int_{S^{n-1}}p_a(\theta)H_\theta(B)\,d\omega(\theta),
 \qquad B\in\mathcal B(O\times Y),\quad 1\le a\le N.
\]
These are finite $V$-valued Borel measures. Indeed, the integrands are
Borel and
\[
 |\Lambda_a|(B)\le\int_{S^{n-1}}|p_a(\theta)|\,|H_\theta|(B)
                     \,d\omega(\theta),\qquad
 \|\Lambda_a\|_{\M}\le C\|p_a\|_\infty\|J\||O|.
\]
Dominated convergence proves countable additivity coordinatewise.
Orthogonal projection of each coordinate of $s_{\rho,c}$ onto $V_k$ yields
\[
 \int_{O\times Y}\rho(x)c(y)\,d\left(H_\theta-
                  \sum_{a=1}^N p_a(\theta)\Lambda_a\right)(x,y)=0
\]
for $d\omega$-almost every $\theta$. Taking countable uniformly dense
families of $\rho\in C_c^\infty(O;\R)$ and $c\in C_0(Y;\R)$ and using the
uniform density of the span of their products in $C_0(O\times Y;\R)$
gives a Borel set $\Theta_0\subset S^{n-1}$ of full $d\omega$-measure
on which $H_\theta=\sum_{a=1}^N p_a(\theta)\Lambda_a$.
Here one first intersects the full-measure sets for the countably many
test pairs and the finitely many coordinates, and then uses continuity
of integration in the uniform norm to identify the finite measures.
In particular $|H_\theta|\ll\tau:=\sum_{a=1}^N|\Lambda_a|$, a finite
positive Borel measure on $O\times Y$, for $\theta\in\Theta_0$.
The graph $\Gamma=\{(\phi(y),y):y\in Y\}$ is Borel, since
$(x,y)\mapsto|x-\phi(y)|$ is Borel.
For $(x,y)\notin\Gamma$ the directions perpendicular to $x-\phi(y)$
form a surface-null set. Thus Tonelli's theorem gives
\[
 \int_{S^{n-1}}\tau(\Sigma_\theta\setminus\Gamma)\,d\omega(\theta)
 =\int_{(O\times Y)\setminus\Gamma}\int_{S^{n-1}}
 \mathbf1_{\{\theta\cdot(x-\phi(y))=0\}}\,d\omega(\theta)\,d\tau(x,y)=0.
\]
The integrand $\theta\mapsto\tau(\Sigma_\theta\setminus\Gamma)$ is
Borel. After deleting its positive set from $\Theta_0$, every
$H_\theta$, $\theta\in\Theta_0$, is carried by $\Gamma$.
To construct the coefficient densities explicitly, put
\[
 \begin{aligned}
 b(y)&=\int_{S^{n-1}}|H_{\theta,y}|(O)\,d\omega(\theta),\\
 v_a(y)&=\int_{S^{n-1}}p_a(\theta)H_{\theta,y}(O)\,d\omega(\theta)
 \quad\text{if }b(y)<\infty,
 \end{aligned}
\]
and set $v_a(y)=0$ on $\{b=\infty\}$. Kernel measurability and Tonelli
give a Borel $b:Y\to[0,\infty]$ with
$\int_Yb\,dy\le C\|J\||O|$. Thus each $v_a:Y\to V$ is Borel and
integrable, with $|v_a(y)|_1\le\|p_a\|_\infty b(y)$ outside that null set.
For the projection $p_Y:O\times Y\to Y$, Fubini gives
\[
 (p_Y)_\#\Lambda_a(B)=\int_B v_a(y)\,dy
 \qquad(B\in\mathcal B(Y)).
\]
Hence $v_a$ is a specified Borel representative of
$d((p_Y)_\#\Lambda_a)/dy$.
The unique degree-$k$ homogeneous extension of $p_a$ defines
$q_a:\Sym^k\R^n\to\R$ by
$q_a(\theta^{\otimes k})=p_a(\theta)$. Set
\[
 Q(y)w=\sum_{a=1}^N q_a(w)v_a(y),\qquad w\in\Sym^k\R^n.
\]
Its matrix coefficients are Borel and integrable. For
$\theta\in\Theta_0$, the measure $H_\theta$ is carried by $\Gamma$ and
$(p_Y)_\#H_\theta=Q(y)\theta^{\otimes k}\,dy$.
The restriction of $p_Y$ to $\Gamma$ is a Borel isomorphism with inverse
$y\mapsto(\phi(y),y)$. Hence
$H_\theta(dx,dy)=Q(y)\theta^{\otimes k}\delta_{\phi(y)}(dx)\,dy$.
To obtain one exceptional set in both variables, choose a countable
uniformly dense family $(f_j)$ in $C_0(O;\R)$. For every coordinate
$\gamma$ and every $j$, the functions
\[
 (\theta,y)\longmapsto
 \int_O f_j\,dH_{\theta,y,\gamma}
       -f_j(\phi(y))(Q(y)\theta^{\otimes k})_\gamma
\]
are Borel and vanish for $dy$-almost every $y$ at each
$\theta\in\Theta_0$, by the preceding measure identity. Tonelli and
countability give one Borel $(d\omega\otimes dy)$-null set outside
which all these equalities hold. Uniform density then identifies the
finite coordinate measures, proving \eqref{eq:graph-section}.
The expression for $s_{\rho,c}$ gives
\eqref{eq:graph-average}.

Fix $\theta\in\Theta_0$ and
$h\in C_c^\infty(O;\R)$. Let $F_\theta:O\times Y\to\R\times Y$,
$F_\theta(x,y)=(\theta\cdot x,y)$, and set
$S_h=(F_\theta)_\#(h\mu_\theta)\in\M(\R\times Y;V)$.
It is finite since
$|S_h|\le(F_\theta)_\#(|h|\,|\mu_\theta|)$.
By \eqref{eq:ridge-singular} and \eqref{eq:kernel-product},
\[
 S_h(dt,dy)=dt\,\nu^h_{\theta,t}(dy),\qquad
 |S_h|(dt,dy)=dt\,|\nu^h_{\theta,t}|(dy).
\]
For $dt$-almost every $t$, Proposition~\ref{prop:ridge} gives a bounded
sequence of real $w_j\in W^{u,1}(Y)$ and a finite measure
$G_t\in\M(Y;V)$ such that
$(D^uw_j)\,dy\overset{*}{\rightharpoonup}G_t$ and
$(G_t)^s=\nu^h_{\theta,t}$ relative to $dy$.
Fix such a $t$. Local Rellich compactness and diagonal extraction over the balls
$B(0,j)\subset\R^m$, $j\ge1$, give a subsequence converging
in $L^1_{\mathrm{loc}}(Y)$ and $dy$-almost everywhere to a real function
$w_t$; relabel this subsequence as $(w_j)$. Fatou's lemma gives
$\|w_t\|_{L^1(Y)}\le\sup_j\|w_j\|_{L^1(Y)}<\infty$. For
$|\gamma|=u$ and $\psi\in C_c^\infty(Y;\R)$,
\[
 \int_Y\psi\,d(G_t)_\gamma
 =\lim_j\int_Y\psi D^\gamma w_j\,dy
 =(-1)^u\lim_j\int_Y w_jD^\gamma\psi\,dy
 =(-1)^u\int_Yw_tD^\gamma\psi\,dy.
\]
Thus $D^uw_t=G_t$ as distributions. The higher-order rank-one theorem
\cite[Theorem~1.6]{dr} applies to $w_t\in L^1$ with finite derivative
measure on $Y=\R^m$ and gives
\[
 \frac{d\nu^h_{\theta,t}}{d|\nu^h_{\theta,t}|}\in\mathcal C_{m,u}
 \qquad |\nu^h_{\theta,t}|\text{-a.e.}
\]
Here and below variation uses the norm $|\cdot|_1$ on $V$.
The theorem is unchanged by this choice: changing the norm multiplies
the nonzero polar by a positive scalar, and $\mathcal C_{m,u}$ is a cone.
For $m=1$ the same conclusion follows from $\mathcal C_{1,u}=V$.
Choose a Borel representative
$s_h:\R\times Y\to V$ of $dS_h/d|S_h|$, with $|s_h|_1\le1$ everywhere.
Testing the two representations of $S_h=s_h|S_h|$ on a countable dense
family in $C_0(Y;\R)$ identifies their fibre measures for $dt$-almost
every $t$:
\[
 \nu^h_{\theta,t}=s_h(t,\cdot)\,|\nu^h_{\theta,t}|.
\]
The preceding rank-one conclusion and Tonelli therefore give
\[
 |S_h|\bigl(\{(t,y):s_h(t,y)\notin\mathcal C_{m,u}\}\bigr)
 =\int_\R\int_Y\mathbf1_{\{s_h(t,y)\notin\mathcal C_{m,u}\}}
                  \,d|\nu^h_{\theta,t}|(y)\,dt=0.
\]

Let $\Gamma_\theta=\{(\theta\cdot\phi(y),y):y\in Y\}$ and let
$\widetilde p_Y:\R\times Y\to Y$ be the projection. Define
$\eta_h=(\widetilde p_Y)_\#(S_h|_{\Gamma_\theta})\in\M(Y;V)$.
The graph $\Gamma_\theta$ is Borel and the restriction of
$\widetilde p_Y$ to it is a Borel isomorphism with inverse
$i_\theta(y)=(\theta\cdot\phi(y),y)$. Borel partitions correspond under
this bijection, so
\[
 |\eta_h|=(\widetilde p_Y)_\#(|S_h|\llcorner\Gamma_\theta),\qquad
 \frac{d\eta_h}{d|\eta_h|}(y)=s_h(\theta\cdot\phi(y),y)
 \quad (|\eta_h|\text{-a.e.}).
\]
In particular the polar of $\eta_h$ is cone-valued. Since
$F_\theta^{-1}(\Gamma_\theta)=\Sigma_\theta$, one also has
$\eta_h=(p_Y)_\#(hH_\theta)=h(\phi(y))Q(y)\theta^{\otimes k}\,dy$.
Writing this Borel integrable density as
$f_h(y)=h(\phi(y))Q(y)\theta^{\otimes k}$, one has
$|\eta_h|=|f_h|_1\,dy$ and
$f_h(y)=|f_h(y)|_1s_h(i_\theta(y))$ for $dy$-almost every $y$.
Thus $f_h(y)\in\mathcal C_{m,u}$ for $dy$-almost every $y$, including
the points where $f_h=0$.
Choose real $0\le h_j\le1$ in $C_c^\infty(O)$, equal to one on
compact sets exhausting $O$. At each fixed $\theta\in\Theta_0$, the
countable intersection of the preceding full-measure sets shows that
$Q(y)\theta^{\otimes k}\in\mathcal C_{m,u}$ for $dy$-almost every $y$.
The set
$\{(\theta,y):Q(y)\theta^{\otimes k}\notin\mathcal C_{m,u}\}$ is Borel,
because $Q$ is Borel and the cone is closed. Tonelli gives, for
$dy$-almost every $y$, membership in the cone for $d\omega$-almost
every $\theta$. Such directions are dense in the sphere. Continuity
of $\theta\mapsto Q(y)\theta^{\otimes k}$ and closedness of the cone
give membership for every $\theta\in S^{n-1}$ at each such $y$.
Homogeneity gives the assertion for all $\xi\in\R^n$.
\end{proof}

\section{Proof of the classification}\label{sec:coupling}

Let $P:W^{u,1}(Y)\to X_{n,k}$ be bounded and real, with $PJ=I$.
Fix $0\le\sigma\in C_c^\infty(O)$, $\sigma\ne0$.
Choose countable rational vector spaces
$\mathcal H\subset C_c^\infty(O;\R)$ and
$\mathcal C\subset C_c^\infty(Y;\R)$ that are uniformly dense in
$C_0(O;\R)$ and $C_0(Y;\R)$, respectively. Include in $\mathcal C$
functions $0\le c_j\le1$ equal to one on $B(0,j)\subset Y$. The admissible output weights are the members of
$\mathcal C$ and the functions $1$ and $1-c_j$. For such a weight $c$
and $h\in\mathcal H$, set
\begin{equation}\label{eq:coupling-symbol}
 a_{c,h}(\xi)
 =\int_{\R^n}e^{-i\xi\cdot x}\sigma(x)
       P[cJ(h e_\xi)](x)\,dx,
 \qquad \xi\in\R^n.
\end{equation}
\begin{proposition}\label{prop:coupling}
There is a finite signed Borel measure $\lambda$ on $O\times Y$,
with a measurable disintegration
$\lambda(dx,dy)=\lambda_y(dx)\,dy$, such that the following hold.
For almost every $\theta\in S^{n-1}$, simultaneously for all
admissible $c$ and all $h\in\mathcal H$,
\begin{equation}\label{eq:coupling-shell}
 \lim_{R\to\infty}\frac1R\int_R^{2R}a_{c,h}(r\theta)\,dr
 =L(c,h):=\int_{O\times Y}h(x)c(y)\,d\lambda(x,y).
\end{equation}
The first marginal of $\lambda$ is $\sigma(x)\,dx$, and
$\lambda_y\in\M(O;\R)$ is purely atomic for almost every $y$.
There are a Borel set $E\subset Y$ with $0<|E|<\infty$,
a Borel map $\phi:E\to O$, and $t>0$ such that
\begin{equation}\label{eq:graph-bound}
 t\le |\lambda_y(\{\phi(y)\})|
 \le C_{\sigma,P}|\mu_{\theta,y}(\{\phi(y)\})|_1
\end{equation}
for almost every $y\in E$ and, for each such $y$, almost every
$\theta\in S^{n-1}$.
\end{proposition}

\begin{proof}
For an admissible $c$, the product rule makes
$M_c:W^{u,1}(Y)\to W^{u,1}(Y)$, $M_cv=cv$, bounded. Thus
$T_c=PM_cJ:X_{n,k}\to X_{n,k}$ is bounded. Temporarily let
$g,h\in C_c^\infty(O;\R)$ and write $a^g_{c,h}$ for
\eqref{eq:coupling-symbol} with $\sigma$ replaced by $g$.
For $r\ge1$, let $w_{r,\theta}=h e_{r\theta}/(ir)^k$ denote
the pair of real tests
$r^{-k}h\cos(r\theta\cdot x-k\pi/2)$ and
$r^{-k}h\sin(r\theta\cdot x-k\pi/2)$. For $|\beta|\le k$,
\[
 D^\beta w_{r,\theta}
 =e_{r\theta}\sum_{\delta\le\beta}\binom\beta\delta
       (ir)^{|\delta|-k}\theta^\delta D^{\beta-\delta}h.
\]
All terms with $|\delta|<k$ tend to zero in the paired $L^1$ norm,
uniformly in $\theta$. The only remaining term is $\theta^\beta h e_{r\theta}$
when $|\beta|=k$; pairing it with any $v\in L^\infty(\R^n)$
gives a quantity tending to zero uniformly in $\theta$, by the
Riemann--Lebesgue lemma for $vh\in L^1(\R^n)$. The map
$f\mapsto(D^\beta f)_{|\beta|\le k}$ is an isometry into a finite
$\ell^1$-sum of $L^1$ spaces. Applying Hahn--Banach to the two real components therefore gives
\[
 \operatorname{Re}w_{r_i,\theta_i}\rightharpoonup0,\qquad
 \operatorname{Im}w_{r_i,\theta_i}\rightharpoonup0
 \quad\text{in }X_{n,k}
\]
whenever $r_i\to\infty$ and $\theta_i\in S^{n-1}$.

For later use, if a sequence $v_i$ is weakly null in $W^{s,1}(Z)$,
where $s\ge1$ and $Z=\R^d$ for some $d\ge1$, then
$v_i\to0$ in $W^{s-1,1}(Z)$. Indeed, each derivative sequence is
relatively weakly compact in $L^1(Z)$. For $B_M=B(0,M)$, the
Dunford--Pettis theorem gives
\[
 \lim_{M\to\infty}\sup_i\int_{Z\setminus B_M}|D^\beta v_i|=0
 \qquad(|\beta|\le s).
\]
On each $B_M$, Rellich compactness and weak convergence imply
$v_i\to0$ in $W^{s-1,1}(B_M)$: any subsequence has a further
subsequence converging there, and its limit must be zero.
Combining the local convergence with the displayed tail bound proves
the assertion. Apply it to the images under $J$ and $T_c$ of both
$\operatorname{Re}w_{r_i,\theta_i}$ and
$\operatorname{Im}w_{r_i,\theta_i}$. Since the paired norm is bounded
by the sum of the two real norms, the sequential criterion for uniform
convergence gives
\begin{equation}\label{eq:coupling-lower}
 \sup_{\theta\in S^{n-1}}\|Jw_{r,\theta}\|_{W^{u-1,1}(Y),\mathrm{pair}}\to0,
 \qquad
 \sup_{\theta\in S^{n-1}}\|T_cw_{r,\theta}\|_{X_{n,k-1},\mathrm{pair}}\to0.
\end{equation}

Since $gT_cw_{r,\theta}$ has compact support, distributional
integration by parts gives
\begin{equation}\label{eq:coupling-ibp}
 \theta^\alpha a^g_{c,h}(r\theta)
 =\int_{\R^n}e^{-ir\theta\cdot x}
       D^\alpha(gT_cw_{r,\theta})(x)\,dx,
 \qquad |\alpha|=k.
\end{equation}
By the product rule and \eqref{eq:coupling-lower}, replacing
$D^\alpha(gT_cw_{r,\theta})$ by $gD^\alpha T_cw_{r,\theta}$
changes this integral by $o(1)$ uniformly in $\theta$.
Apply \eqref{eq:graph-average} to $T_c$ and the map equal to the
identity on $O$ and to a fixed point of $O$ elsewhere. Let $Q_c$
be its tensor field. For almost every $\theta$,
\[
 \lim_{R\to\infty}\theta^\alpha
       \frac1R\int_R^{2R}a^g_{c,h}(r\theta)\,dr
 =p_\alpha(\theta),
 \qquad
 p_\alpha(\xi)=\int_O gh\,(Q_c(x)\xi^{\otimes k})_\alpha\,dx.
\]
These are real homogeneous polynomials of degree $k$.
For $\alpha=ke_1,ke_2$ one obtains
$\xi_2^kp_{ke_1}(\xi)=\xi_1^kp_{ke_2}(\xi)$, initially almost
everywhere on the sphere and then everywhere by continuity and
homogeneity. Since $\xi_1^k$ and $\xi_2^k$ are coprime,
$p_{ke_1}(\xi)=p_{ke_1}(e_1)\xi_1^k$. Dividing outside
$\{\theta_1=0\}$ yields
\[
 \lim_{R\to\infty}\frac1R\int_R^{2R}a^g_{c,h}(r\theta)\,dr
 =L_g(c,h):=\int_O ghb_c\,dx,
 \qquad b_c=(Q_ce_1^{\otimes k})_{ke_1}\in L^1(O).
\]
The field $Q_c$, and therefore $b_c$, is independent of $g,h$.
Put $L=L_\sigma$. Each rational linear relation in $(c,h)$ passes
to the limits on the intersection of the finitely many relevant
full-measure direction sets.

For $v\in W^{u,1}(Y)$, the product rule gives
\[
 \|cv\|_{W^{u,1}(Y)}
 \le\int_Y|c|\,|D^uv|_1\,dy+C_{c,u}\|v\|_{W^{u-1,1}(Y)}.
\]
In \eqref{eq:coupling-ibp} choose $\alpha=ke_j$ with
$|\theta_j|\ge n^{-1/2}$ and use \eqref{eq:coupling-lower} and
$\|D^\alpha P(cJw_{r,\theta})\|_1\le 2\|P\|\|cJw_{r,\theta}\|_{W^{u,1}(Y)}$. With $A=D^uJ$ this gives
\begin{equation}\label{eq:coupling-leading}
 |a^g_{c,h}(r\theta)|
 \le C_{n,k}\|P\|\|g\|_\infty
       \int_Y|c(y)|\,|Aw_{r,\theta}(y)|_1\,dy+o(1).
\end{equation}
For fixed $g,c,h$ the error tends to zero uniformly in $\theta$;
the displayed constant involves no derivatives of these tests.

For $d\ge1$, let $\mathcal D_d$ be the finite family of half-open
dyadic cubes of side $2^{-d}$ that meet $O$. For $D\in\mathcal D_d$,
choose $0\le\psi_{D,j}\le1$ in $C_c^\infty(D^\circ\cap O)$ tending
pointwise to one on $D^\circ\cap O$; take $\psi_{D,j}=0$ if this
set is empty. For independent equiprobable signs
$\epsilon_D\in\{-1,1\}$, put
$v_\epsilon=\sum_{D\in\mathcal D_d}\epsilon_D\psi_{D,j}$.
The supports are disjoint, so $|v_\epsilon|\le1$ and
$v_\epsilon^2=\sum_D\psi_{D,j}^2$. There are only countably many
tests $(\sigma,h)$ and $(\sigma v_\epsilon,hv_\epsilon)$ as
$d,j,c,h$ and the sign vectors vary. Choose a Borel set
$\Theta\subset S^{n-1}$ of full $d\omega$-measure on which all their
scalar limits hold. Such a set can be chosen because the shell
averages are continuous in $R$ and $\theta$, so their convergence
to the prescribed constants is expressed by countably many
conditions with rational $R$.
For $\theta\in\Theta$,
\[
 L_{\sigma v_\epsilon}(c,hv_\epsilon)
 =\int_O\sigma h b_c\sum_{D\in\mathcal D_d}\psi_{D,j}^2\,dx,
\]
independently of the signs.

Fix $\theta\in\Theta$. By \eqref{eq:ridge}, the $\gamma$-coordinate
of $A(hv_\epsilon e_{r\theta}/(ir)^k)$ differs in $L^1(Y)$ by
$o(1)$ from $\sum_D\epsilon_DZ_{D,\gamma}(r,\cdot)$, where
\[
 Z_{D,\gamma}(r,y)
 =\int_O h\psi_{D,j}e_{r\theta}\,d\mu_{\theta,y,\gamma},
 \qquad
 |Z_{D,\gamma}(r,y)|\le\beta_{\gamma,y}(D\cap O),
 \qquad
 \beta_{\gamma,y}=|h|\,|\mu_{\theta,y,\gamma}|.
\]
Here $\beta_{\gamma,y}$ is a finite positive measure on $O$.
For fixed $d,j$, the error is uniform over the finitely many sign
vectors and coordinates. Independence gives
\[
 \mathbb E\left|\sum_D\epsilon_D Z_{D,\gamma}\right|
 \le\left(\mathbb E\left|\sum_D\epsilon_DZ_{D,\gamma}\right|^2\right)^{1/2}
 =\left(\sum_D|Z_{D,\gamma}|^2\right)^{1/2}.
\]
Average \eqref{eq:coupling-leading} over the signs and over
$r\in[R,2R]$, and then let $R\to\infty$. Since
$\|\sigma v_\epsilon\|_\infty\le\|\sigma\|_\infty$, we obtain
\[
 \left|\int_O\sigma h b_c\sum_D\psi_{D,j}^2\,dx\right|
 \le C_{\sigma,P}\int_Y|c(y)|
       \sum_{|\gamma|=u}
       \left(\sum_{D\in\mathcal D_d}\beta_{\gamma,y}(D\cap O)^2\right)^{1/2}dy.
\]
For fixed $d$, the sum of the squares of the cutoffs tends to one
off the dyadic boundaries. Dominated convergence with respect to
$|\sigma hb_c|\,dx$ therefore replaces the left side by $|L(c,h)|$.

For a finite positive measure $\beta$ on $\mathcal B(O)$, put
$\operatorname{At}(\beta)=\{x\in O:\beta(\{x\})>0\}$.
This set is countable, since each set of atoms of mass at least $1/q$
is finite, for $q\in\mathbb N$. The sets
\[
 S_d=\bigcup_{D\in\mathcal D_d}(D\cap O)\times(D\cap O)
\]
decrease to $\{(x,x):x\in O\}$. Continuity from above and Tonelli's
theorem give
\[
 \sum_D\beta(D\cap O)^2
 =(\beta\otimes\beta)(S_d)
 \downarrow\int_O\beta(\{x\})\,d\beta(x)
 =\sum_{x\in\operatorname{At}(\beta)}\beta(\{x\})^2.
\]
The square root of the last expression is at most the sum of the
atomic masses. By \eqref{eq:kernel-evaluation},
$a(\theta,y,x)=|\mu_{\theta,y}|(\{x\})$ is Borel on
$S^{n-1}\times Y\times O$. Define a finite positive measure on
$\mathcal B(O)$ by
\[
 \alpha_{\theta,y}(B)
 =\int_B\mathbf1_{\{a(\theta,y,x)>0\}}\,d|\mu_{\theta,y}|(x).
\]
The joint indicator is Borel, so the kernel integral criterion in
Section~\ref{sec:intro} proves that $(\theta,y)\mapsto\alpha_{\theta,y}$
is a Borel kernel. It is the restriction of $|\mu_{\theta,y}|$ to
its countable set of atoms and satisfies
$0\le\alpha_{\theta,y}\le|\mu_{\theta,y}|$.
The coordinate definition of variation gives
\[
 \sum_{|\gamma|=u}
       \sum_{x\in\operatorname{At}(\beta_{\gamma,y})}
       \beta_{\gamma,y}(\{x\})
 =\int_O|h|\,d\alpha_{\theta,y}.
\]
The integrands before taking the limit in $d$ are bounded by
$|c(y)|\|h\|_\infty|\mu_{\theta,y}|(O)$, which is integrable by
\eqref{eq:ridge-marginals}. Hence
\begin{equation}\label{eq:coupling-domination}
 |L(c,h)|
 \le C_{\sigma,P}\int_Y|c(y)|
       \int_O|h|\,d\alpha_{\theta,y}\,dy
 \qquad(\theta\in\Theta).
\end{equation}

Fix $\theta_0\in\Theta$ and put
$m_{\theta,h}(y)=C_{\sigma,P}\int_O|h|\,d\alpha_{\theta,y}$.
This is a nonnegative Borel function, and
$m_{\theta,h}\,dy$ is a finite positive measure on $\mathcal B(Y)$
by \eqref{eq:ridge-marginals}.
For $h\in\mathcal H$, \eqref{eq:coupling-domination} makes
$c\mapsto L(c,h)$ a bounded rational-linear functional on
$\mathcal C\subset L^1(Y,m_{\theta_0,h}\,dy)$; the same estimate
shows that it depends only on the class modulo this measure.
This subspace is dense
by uniform density in $C_0(Y)$ and regularity of the finite measure
$m_{\theta_0,h}\,dy$. The functional therefore extends continuously,
and rational approximation of scalars makes its extension real linear.
By $L^1$ duality it is integration against a function
$w_h\in L^\infty(Y,m_{\theta_0,h}\,dy)$ with $\|w_h\|_\infty\le1$.
Choose a Borel representative, put $z_h=w_hm_{\theta_0,h}$ where
$m_{\theta_0,h}>0$, and put $z_h=0$ elsewhere. Then
$z_h\in L^1(Y;\R)$ and
\[
 L(c,h)=\int_Y c z_h\,dy\quad(c\in\mathcal C),\qquad
 |z_h|\le m_{\theta_0,h}\quad dy\text{-a.e.}
\]
The class $z_h$ is unique because these continuous tests determine
$z_h\,dy$. For each $\theta\in\Theta$, uniform density extends
\eqref{eq:coupling-domination} to $c\in C_0(Y)$, and the variation
formula gives $|z_h|\le m_{\theta,h}$ $dy$-almost everywhere.
Uniqueness makes $h\mapsto z_h$ rational linear, and
$\alpha_{\theta_0,y}\le|\mu_{\theta_0,y}|$ together with
\eqref{eq:ridge-marginals} gives
\[
 \|z_h\|_1\le C_{\sigma,P}\int_Y\int_O|h|\,d\alpha_{\theta_0,y}\,dy
 \le C_{\sigma,P,n,k}\|J\|\,\|h\|_{L^1(O)}.
\]
As $\mathcal H$ is dense in $L^1(O)$, the map extends to a bounded
real linear operator $S:L^1(O;\R)\to L^1(Y;\R)$; continuity extends
rational linearity to real linearity.

Apply the operator representation established in the proof of
Proposition~\ref{prop:ridge} to $S$, with scalar range and a one-point
parameter space. Its hypotheses hold by the preceding bound, and
the parameter measurability condition is vacuous. We obtain a Borel
kernel $y\mapsto\lambda_y\in\M(O;\R)$ satisfying
\[
 Sh(y)=\int_O h\,d\lambda_y\quad(dy\text{-a.e.}),
 \qquad \int_Y|\lambda_y|(H)\,dy\le\|S\|\,|H|
 \quad(H\in\mathcal B(O)).
\]
The first equality is understood for each $h\in L^1(O;\R)$ and a
Borel representative of $h$, with an exceptional $dy$-null set that
may depend on $h$.
In particular $\int_Y|\lambda_y|(O)\,dy\le\|S\||O|<\infty$.
For a fixed $\theta\in\Theta$, intersect the full-measure sets on
which the representation and $|z_h|\le m_{\theta,h}$ hold over
$h\in\mathcal H$. On this common set, uniform density in $C_0(O)$
gives
$|\int h\,d\lambda_y|\le C_{\sigma,P}\int|h|\,d\alpha_{\theta,y}$
for every $h\in C_0(O;\R)$. The variation formula yields
\begin{equation}\label{eq:coupling-fibre}
 |\lambda_y|\le C_{\sigma,P}\alpha_{\theta,y}
 \qquad\text{for $dy$-almost every $y$ at each $\theta\in\Theta$}.
\end{equation}
In particular $\lambda_y$ is purely atomic for almost every $y$.
The kernel defines a finite signed Borel measure
$\lambda(dx,dy)=\lambda_y(dx)\,dy$ on $O\times Y$ by
\eqref{eq:kernel-product}, with
$|\lambda|(dx,dy)=|\lambda_y|(dx)\,dy$, and
$L(c,h)=\int hc\,d\lambda$ for $c\in\mathcal C$, $h\in\mathcal H$.

Since $PJ=I$, $L(1,h)=a_{1,h}(\xi)=\int_O\sigma h\,dx$.
Furthermore
$|L(1-c_j,h)|\le\int_Y(1-c_j)m_{\theta_0,h}\,dy\to0$
by dominated convergence. The representation for $c_j$ gives
$L(c_j,h)=\int hc_j\,d\lambda\to\int h\,d\lambda$.
Using $L(1,h)=L(c_j,h)+L(1-c_j,h)$ and uniform density of
$\mathcal H$ in $C_0(O)$ gives
$\lambda(H\times Y)=\int_H\sigma\,dx$ for every $H\in\mathcal B(O)$.
It also proves the representation for $c=1$ and $1-c_j$, completing
\eqref{eq:coupling-shell}. In particular
$\lambda(O\times Y)=\int_O\sigma\,dx>0$.

For each rational $t>0$ consider the relation
\[
 R_t=\{(y,x)\in Y\times O:|\lambda_y|(\{x\})>t\}.
\]
It is Borel by \eqref{eq:kernel-evaluation} applied to the positive
kernel $|\lambda_y|$. Its section
$(R_t)_y=\{x\in O:(y,x)\in R_t\}$ has fewer than
$|\lambda_y|(O)/t$ elements when it is nonempty, and hence is finite.
Both $Y$ and $O$
are standard Borel spaces. The Lusin--Novikov uniformization theorem
\cite[Theorem~18.10]{kechris} therefore gives a Borel projection
$E_t=\operatorname{proj}_Y R_t$ and a Borel map
$\phi_t:E_t\to O$ satisfying $(y,\phi_t(y))\in R_t$.
Nonzero purely atomic fibres occur on a set of positive $dy$-measure,
since $\lambda(O\times Y)>0$. Their base points belong to
$\bigcup_{t\in\mathbb Q,\,t>0}E_t$, so some $E=E_t$ has positive
measure. For $\phi=\phi_t$,
\[
 t|E|\le\int_E|\lambda_y|(O)\,dy<\infty,
 \qquad t<|\lambda_y(\{\phi(y)\})|\quad(y\in E).
\]
Finally,
$\alpha_{\theta,y}(\{\phi(y)\})
=|\mu_{\theta,y}(\{\phi(y)\})|_1$.
These evaluations are Borel in $(\theta,y)$ by
\eqref{eq:kernel-evaluation} and the Borel measurability of $\phi$.
Consequently the set
\[
 N=\{(\theta,y)\in\Theta\times E:
       |\lambda_y(\{\phi(y)\})|
       >C_{\sigma,P}|\mu_{\theta,y}(\{\phi(y)\})|_1\}
\]
is Borel. For each $\theta\in\Theta$, \eqref{eq:coupling-fibre}
gives $\int_E\mathbf1_N(\theta,y)\,dy=0$. Tonelli therefore yields
\[
 \int_E\int_{S^{n-1}}\mathbf1_N(\theta,y)\,d\omega(\theta)\,dy=0.
\]
Since $\omega(\Theta)=1$, the upper bound in \eqref{eq:graph-bound}
holds for $dy$-almost every $y\in E$ and then for
$d\omega$-almost every $\theta$, as asserted.
\end{proof}

Fix $\lambda$, $E$ and $\phi$ as in Proposition~\ref{prop:coupling}.
Extend $\phi$ to $Y$ by a fixed point of $O$, and let $Q$ be the field
in Proposition~\ref{prop:tensor} for this extension. For
$\gamma\in\mathbb N_0^m$ with $|\gamma|=u$ and $y\in Y$, define
$q_{\gamma,y}(\xi)=(Q(y)\xi^{\otimes k})_\gamma$, $\xi\in\R^n$.
These are real homogeneous polynomials of degree $k$; their ambient
space is denoted by $\mathcal P_k(\R^n)$.

\begin{proposition}\label{prop:span}
For $dy$-almost every $y\in E$ with $\lambda_y(\{\phi(y)\})\ne0$,
the polynomials $q_{\gamma,y}$, $|\gamma|=u$, span $\mathcal P_k(\R^n)$.
\end{proposition}

\begin{proof}
For $h\in\mathcal H$ use the Borel representative
$z_h(y)=\int_Oh\,d\lambda_y$. It belongs to $L^1(Y;\R)$ because
$|z_h(y)|\le\|h\|_\infty|\lambda_y|(O)$.
For each $\ell\in\mathbb Z^n\setminus\{0\}$, the map
$U\mapsto\theta_\ell(U)=U\ell/|\ell|$ sends Haar probability measure
on $O(n)$ to $d\omega$. Thus the full-measure direction set in
\eqref{eq:coupling-shell} contains every $\theta_\ell(U)$ for almost
every $U$. If $N\subset S^{n-1}\times E$ is a Borel product-null set
outside which \eqref{eq:graph-section} holds, Tonelli gives
\[
 \int_{O(n)}\int_E\mathbf1_N(\theta_\ell(U),y)\,dy\,dU
 =\int_E\int_{S^{n-1}}\mathbf1_N(\theta,y)\,d\omega(\theta)\,dy=0.
\]
Countability of the nonzero lattice vectors therefore permits one
choice of $U\in O(n)$ such that both assertions hold for every $\ell$.
Fix this $U$, and write $\theta_\ell=U\ell/|\ell|$ and $x_y=\phi(y)$.
For all admissible $c$, all $h\in\mathcal H$ and all $\ell\ne0$,
the substitution $s=r|\ell|$ in \eqref{eq:coupling-shell} gives
\[
 \frac1R\int_R^{2R}a_{c,h}(rU\ell)\,dr
 =\frac1{R|\ell|}\int_{R|\ell|}^{2R|\ell|}
       a_{c,h}(s\theta_\ell)\,ds
 \longrightarrow L(c,h)=\int_Yc z_h\,dy.
\]
Outside one $dy$-null subset of $E$, \eqref{eq:graph-section} also gives
\[
 |\ell|^k\mu_{\theta_\ell,y}(\{x_y\})=Q(y)((U\ell)^{\otimes k})
 \qquad(\ell\in\mathbb Z^n\setminus\{0\}).
\]

Equip $\T^n$ with Haar probability measure. Fix $c\in\mathcal C$,
$h\in\mathcal H$, $|\alpha|=k$, and a real mean-zero trigonometric
polynomial $F(\beta)=\sum_{\ell\in\Lambda}f_\ell e^{i\ell\cdot\beta}$,
where $\Lambda\subset\mathbb Z^n\setminus\{0\}$ is finite and
$f_{-\ell}=\overline{f_\ell}$. Define
\[
 \begin{split}
 D_{U,\alpha}&=(U\nabla_\beta)^\alpha,\\
 S_rF(\beta)&=\sum_{\ell\in\Lambda}f_\ell a_{c,h}(rU\ell)
                                      e^{i\ell\cdot\beta},\\
 H_{r,\eta}(x)&=r^{-k}h(x)F(rU^{\mathsf T}x+\eta).
 \end{split}
\]
Here $(U\nabla_\beta)^\alpha=\prod_{i=1}^n
(\sum_{j=1}^nU_{ij}\partial_{\beta_j})^{\alpha_i}$. Since $c,h,\sigma$
and the operators are real,
$a_{c,h}(-\xi)=\overline{a_{c,h}(\xi)}$, so $S_rF$ is real-valued.
For $V_{r,\ell}=\sigma P[cJ(he_{rU\ell})]$, integration by parts gives
\[
 r^{-k}\int_{\R^n}e_{-rU\ell}D^\alpha V_{r,\ell}\,dx
 =(iU\ell)^\alpha a_{c,h}(rU\ell).
\]
The derivative $D_x^\alpha(\sigma P[cJH_{r,\eta}])$ is the finite sum
$r^{-k}\sum_{\ell\in\Lambda}f_\ell e^{i\ell\cdot\eta}
D^\alpha V_{r,\ell}$. For each fixed $r$, choose Borel representatives
of these finitely many $L^1(dx)$ coefficients. The resulting function
of $(x,\eta)$ is jointly Borel and different choices agree outside
one $dx$-null set for every $\eta$. Substituting
$\eta=\beta-rU^{\mathsf T}x$ after differentiating is therefore
well defined as an integral. The preceding identity yields
\[
 D_{U,\alpha}S_rF(\beta)=\int_{\R^n}
 [D_x^\alpha(\sigma P[cJH_{r,\eta}])(x)]_
                 {\eta=\beta-rU^{\mathsf T}x}\,dx.
\]
For each $x$ the substitution is a translation on the torus. Taking
absolute values and integrating in $\beta$, followed by the product
rule for $\sigma$ and boundedness of $P$, gives
\begin{equation}\label{eq:packet-insertion}
 \|D_{U,\alpha}S_rF\|_1
 \le\int_{\T^n}\|D_x^\alpha(\sigma P[cJH_{r,\eta}])\|_1\,d\eta
 \le C_{\sigma,P}\int_{\T^n}
           \|cJH_{r,\eta}\|_{W^{u,1}(Y)}\,d\eta.
\end{equation}
Each input $r^{-k}he_{rU\ell}$ is $(i|\ell|)^k$ times the normalized
input at frequency $r|\ell|$ and direction $\theta_\ell$.
The lower-order decay \eqref{eq:coupling-lower} therefore implies
\[
 \sup_{\eta\in\T^n}\|JH_{r,\eta}\|_{W^{u-1,1}(Y)}
 \le\sum_{\ell\in\Lambda}|f_\ell|
        \|J(r^{-k}he_{rU\ell})\|_{W^{u-1,1}(Y)}\longrightarrow0.
\]
By the product rule for $c$, the last member of
\eqref{eq:packet-insertion} is consequently bounded by
\[
 C_{\sigma,P}\int_Y|c(y)|\int_{\T^n}
               |D^uJH_{r,\eta}(y)|_1\,d\eta\,dy+o(1).
\]
The constant is independent of $c,h,F$; the error may depend on these
fixed tests.

For $\ell\in\Lambda$ put
$I_{r,\ell}(y)=\int_Oh(x)e^{irU\ell\cdot x}\,d\mu_{\theta_\ell,y}(x)$.
Equation~\eqref{eq:ridge} and finite summation give
\[
 D^uJH_{r,\eta}(y)=\sum_{\ell\in\Lambda}f_\ell(i|\ell|)^k
      e^{i\ell\cdot\eta}I_{r,\ell}(y)+o_{L^1(dy\,d\eta)}(1).
\]
For $y\in E$ outside the previously excluded null set, the contribution
of $\{x_y\}$ to coordinate $\gamma$ is
\[
 h(x_y)\sum_{\ell\in\Lambda}f_\ell i^kq_{\gamma,y}(U\ell)
                 e^{i\ell\cdot(\eta+rU^{\mathsf T}x_y)}
 =h(x_y)[q_{\gamma,y}(U\nabla_\beta)F](\eta+rU^{\mathsf T}x_y).
\]
All modes have the same translation, so the $L^1(d\eta)$ norm is
$|h(x_y)|\|q_{\gamma,y}(U\nabla_\beta)F\|_1$. Put
\[
 \begin{split}
 A_y(F)&=\sum_{|\gamma|=u}\|q_{\gamma,y}(U\nabla_\beta)F\|_1,\\
 B_h(y)&=\mathbf1_E(y)|h(x_y)|A_y(F)
 +\sum_{\ell\in\Lambda}|f_\ell||\ell|^k
                     \int_{O\setminus G_y}|h|\,d|\mu_{\theta_\ell,y}|,
 \end{split}
\]
where $G_y=\{x_y\}$ on $E$ and $G_y=\varnothing$ elsewhere.
The function $(y,\beta)\mapsto
q_{\gamma,y}(U\nabla_\beta)F(\beta)$ is Borel, being a finite sum
with Borel coefficients, so $y\mapsto A_y(F)$ is Borel by Tonelli.
The set $\{(x,y):x\in G_y\}$ is Borel, and the kernel integral
criterion makes the remaining term of $B_h$ Borel as well. Moreover,
$A_y(F)\le\sum_{\ell\in\Lambda}|f_\ell|
|Q(y)((U\ell)^{\otimes k})|_1$, so integrability of the coefficients
of $Q$ and \eqref{eq:ridge-marginals} give $B_h\in L^1(Y)$.
Thus $B_h\,dy$ is a finite positive Borel measure on $Y$.
Estimating the remaining parts of the measures by their variations
therefore gives
\[
 \|D_{U,\alpha}S_rF\|_1
 \le C_{\sigma,P}\int_Y|c|B_h\,dy+o(1).
\]
The shell averages of the finitely many coefficients of
$D_{U,\alpha}S_rF$ converge to those of
$L(c,h)D_{U,\alpha}F$. The averages thus converge uniformly on
$\T^n$, and the triangle inequality yields
\[
 \left|\int_Yc z_h\,dy\right|\|D_{U,\alpha}F\|_1
 \le C_{\sigma,P}\int_Y|c|B_h\,dy.
\]
Uniform density of $\mathcal C$ extends this inequality to every real
$c\in C_0(Y)$. The characterization of total variation by continuous
tests gives the measure inequality
$\|D_{U,\alpha}F\|_1|z_h|\,dy\le C_{\sigma,P}B_h\,dy$.
Equivalently,
\[
 |z_h(y)|\|D_{U,\alpha}F\|_1\le C_{\sigma,P}B_h(y)
 \qquad(dy\text{-a.e. }y).
\]
Indeed, for each nonnegative $v\in C_c(Y)$ take the supremum over
$c\in C_0(Y;\R)$ with $|c|\le v$ to obtain this domination against $v$.

Choose a common full-measure set for all $h\in\mathcal H$, all
$|\alpha|=k$ and all mean-zero trigonometric polynomials with rational
sine and cosine coefficients. Exclude also the null sets where
$|\lambda_y|(O)$ or any $|\mu_{\theta_\ell,y}|(O)$ is infinite.
At each remaining $y$ the map $h\mapsto z_h(y)$ is continuous in the
uniform norm, and
\[
 |B_h(y)-B_{h'}(y)|\le\|h-h'\|_\infty
 \left(A_y(F)+\sum_{\ell\in\Lambda}|f_\ell||\ell|^k
                           |\mu_{\theta_\ell,y}|(O)\right).
\]
Thus the pointwise inequality extends to every real $h\in C_0(O)$.
Fix such a $y\in E$ and choose $h_j\in C_c(O)$ with $0\le h_j\le1$,
$h_j(x_y)=1$ and $\operatorname{supp}h_j\subset B(x_y,1/j)$.
Then $h_j\to\mathbf1_{\{x_y\}}$ pointwise. Dominated convergence with
respect to $|\lambda_y|$ and each of the finitely many variations
$|\mu_{\theta_\ell,y}|$ gives
$z_{h_j}(y)\to\lambda_y(\{x_y\})$ and $B_{h_j}(y)\to A_y(F)$.
Consequently,
\begin{equation}\label{eq:packet-point}
 |\lambda_y(\{x_y\})|\|D_{U,\alpha}F\|_1
 \le C_{\sigma,P}\sum_{|\gamma|=u}
                \|q_{\gamma,y}(U\nabla_\beta)F\|_1.
\end{equation}
Approximating the finitely many coefficients extends this inequality
from rational to arbitrary real trigonometric polynomials; constants
are annihilated because $k\ge1$. Fej\'er approximation in $C^k(\T^n;\R)$ then gives
it for every smooth real periodic $F$.

At a point where $\lambda_y(\{x_y\})\ne0$, all the operators in
\eqref{eq:packet-point} have real constant coefficients and are
homogeneous of order $k$. The periodic form of Ornstein's theorem
\cite[p.~901, (1.1)]{kw-bernstein}, after omission of any zero operators
on the right, gives real coefficients $b_{\alpha\gamma}$ satisfying
\[
 (U\xi)^\alpha=\sum_{|\gamma|=u}b_{\alpha\gamma}q_{\gamma,y}(U\xi)
 \qquad(\xi\in\R^n,\ |\alpha|=k).
\]
Substituting
$\xi=U^{\mathsf T}z$ in the polynomial identity puts every monomial
$z^\alpha$, $|\alpha|=k$, in the asserted span.
\end{proof}

\begin{lemma}\label{lem:indices}
Let $n\ge2$ and $m,k,u\ge1$. Suppose that a real linear injection
$Q:\Sym^k\R^n\to\Sym^u\R^m$ satisfies
\[
 Q(x^{\otimes k})\in\mathcal C_{m,u}\qquad(x\in\R^n).
\]
Then $n\le m$ and $u$ divides $k$.
\end{lemma}

\begin{proof}
Define $F:\R^n\to\Sym^u\R^m$ by $F(x)=Q(x^{\otimes k})$,
and regard its coordinates $F_\gamma$, $\gamma\in\mathbb N_0^m$,
$|\gamma|=u$, as elements of the unique factorization domain
$S=\R[X_1,\ldots,X_n]$. Each nonzero $F_\gamma$ is homogeneous
of degree $k$. Since $Q$ is injective, $Q^*$ is surjective.
The coordinate functionals on $\Sym^u\R^m$ therefore pull back
to a spanning family in $(\Sym^k\R^n)^*$. Under the identification
$\ell\mapsto[x\mapsto\ell(x^{\otimes k})]$, their polynomials
$F_\gamma$ span $\mathcal P_k(\R^n)$. A common divisor of the
nonzero $F_\gamma$ consequently divides both $X_1^k$ and $X_2^k$;
these monomials are coprime because $n\ge2$. Hence
\[
 \gcd\{F_\gamma:F_\gamma\ne0\}=1
\]
up to multiplication by a nonzero constant.

Choose $x_0\ne0$. Injectivity gives $F(x_0)\ne0$, so the cone
condition implies $F(x_0)=av^{\otimes u}$ for $a\ne0$, $v\ne0$.
Choose $j$ with $v_j\ne0$, and put
$H_i=F_{e_i+(u-1)e_j}$ for $1\le i\le m$. Here $e_i$ denotes
the $i$th standard coordinate multi-index, and $H_j=F_{ue_j}$
is a nonzero polynomial. At every $x$ in the nonempty open set
where $H_j(x)\ne0$, choose $a_x\in\R$ and $v_x\in\R^m$ with
$F(x)=a_xv_x^{\otimes u}$. Then $(v_x)_j\ne0$ and
$H_i(x)/H_j(x)=(v_x)_i/(v_x)_j$. Therefore
\[
 H_j^{u-1}F_\gamma
 =\prod_{i:\,\gamma_i>0}H_i^{\gamma_i}
 \qquad(|\gamma|=u).
\]
These are identities in $S$, because polynomials agreeing on a
nonempty real open set agree everywhere.

Let $g$ be a greatest common divisor of the nonzero $H_i$, and
write $H_i=gp_i$, with $p_i=0$ when $H_i=0$. The nonzero $p_i$
have greatest common divisor one. In the fraction field of $S$
the identities become
\[
 F_\gamma=c\prod_{i:\,\gamma_i>0}p_i^{\gamma_i},
 \qquad c=g^uH_j^{1-u}=r/s,
 \qquad r,s\in S\setminus\{0\},\quad\gcd(r,s)=1.
\]
Taking $\gamma=ue_i$ gives $sF_{ue_i}=rp_i^u$. If an irreducible
polynomial divided $s$, it would not divide $r$ and would therefore
divide every nonzero $p_i$, contrary to their coprimality. Thus
$s$ is a unit and $c\in S$. This polynomial divides every nonzero
$F_\gamma$, so their common-divisor condition forces
$c\in\R\setminus\{0\}$. Since $p_j\ne0$ and
$F_{ue_j}=cp_j^u$, comparison of degrees yields
$k=u\deg p_j$. In particular $u\mid k$ and $k\ge u$.

The dimension of $\Sym^s\R^d$ is $\binom{d+s-1}{s}$ and is
nondecreasing in $s$. Injectivity of $Q$ and $k\ge u$ give
\[
 \binom{n+u-1}{u}\le\binom{n+k-1}{k}
 \le\binom{m+u-1}{u}.
\]
For fixed $u\ge1$, the outer expression is strictly increasing
in the dimension parameter, so $n\le m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $J:X_{n,k}\to X_{m,u}$ and $P:X_{m,u}\to X_{n,k}$ be the
bounded real linear operators in the hypothesis, with $PJ=I$, and
write $Y=\R^m$. Fix a bounded open
cube $O\subset\R^n$ and a nonzero
$\sigma\in C_c^\infty(O)$ with $\sigma\ge0$.
Proposition~\ref{prop:coupling} gives a measurable set $E\subset Y$
of positive Lebesgue measure and a measurable map $\phi:E\to O$
such that $\lambda_y(\{\phi(y)\})\ne0$ for almost every $y\in E$.
Extend $\phi$ by a fixed point of $O$ outside $E$, and take the
field $Q$ from Proposition~\ref{prop:tensor}. Since $E$ has positive
measure, choose $y\in E$ where both the cone condition and the
spanning conclusion of Proposition~\ref{prop:span} hold.

The coordinate functionals on $\Sym^u\R^m$, pulled back by $Q(y)^*$,
correspond to the polynomials $q_{\gamma,y}$ under the identification
of $(\Sym^k\R^n)^*$ with $\mathcal P_k(\R^n)$. These polynomials
span the latter space, so $Q(y)^*$ is surjective. Thus every
functional on $\Sym^k\R^n$ vanishes on $\ker Q(y)$, which forces
$\ker Q(y)=\{0\}$. Lemma~\ref{lem:indices} now gives $n\le m$
and $u\mid k$.

If $n=m=d\ge2$, injectivity also gives
\[
 \binom{d+k-1}{k}=\dim\Sym^k\R^d
 \le\dim\Sym^u\R^d=\binom{d+u-1}{u}.
\]
For $b_s=\binom{d+s-1}{s}$ one has
$b_{s+1}/b_s=(d+s)/(s+1)>1$, so $k\le u$.
Together with $u\mid k$ and positivity, this implies $k=u$.
\end{proof}

\section*{Acknowledgments}

The present manuscript was generated exclusively by GPT-Astra 6.2
in response to a request to solve the problem and a series of
follow-up prompts. It has so far undergone almost no human revision, and the mathematical arguments have not been subjected to systematic independent verification.

\end{document}